\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[hmargin=25mm,vmargin=24mm]{geometry}
\usepackage{enumitem}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage[capitalize,nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Common inputs and exact dimension for stationary similarity systems}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}

\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\arX}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\cF}{\mathcal F}

\newcommand{\id}{\mathbf 1}
\newcommand{\KL}{D_{\rm KL}}

\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\cP}{\mathcal P}
\newcommand{\cA}{\mathcal A}
\newcommand{\cC}{\mathcal C}

\newcommand{\aff}{\operatorname{aff}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\dir}{\operatorname{dir}}

\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\OO}{\mathrm O}

\DeclareMathOperator{\Law}{Law}

\newtheorem{definition}[theorem]{Definition}

\hypersetup{pdfauthor={Axel Hu (sponsor)}}
\newcommand{\paperhead}[1]{%
  \thispagestyle{plain}
  \begingroup\centering
  {\LARGE\bfseries #1\par}
  \vskip 7pt
  {\normalsize Sponsored by \textbf{Axel Hu}\enspace\textperiodcentered\enspace
    30 December 2026\par}
  \vskip 3pt
  {\small\sffamily Research, writing and Lean formalization by OpenAI Codex\par}
  \endgroup\vskip 1.5mm}
\begin{document}
\paperhead{Common inputs and exact dimension for stationary similarity systems}
\begin{abstract}
Let a finite system of similarities of $\R^d$ be coded by any
stationary ergodic process. Suppose only the linear parts are
algebraic. Partition the words of one length into classes, each
admitting a common bounded input whose images lie in a single
affine $j$-plane. The dimension is the limit of the least class
entropy divided by the mean logarithmic contraction, plus $j$,
optimized over $j$. For arbitrary real coefficients we have the
same formula at the natural precision and at every fixed finer
exponential precision.

A second formula uses exact equality of projected maps. Within
the direction of the conditional affine span, discard the largest
subspace whose removal costs its full dimension. The dimension
equals this cost plus the entropy rate of the remaining maps
divided by the Lyapunov exponent. The two subspaces are shared
by past and future and are countably valued. The arithmetic step
uses a family of conserved quadratic polynomials and a single
exceptional set for all their conditional small-value tests.

In dimension three positive rotation entropy gives the ordinary
map-entropy formula unless the law of the point is purely atomic.
We give full-support examples of the obstruction, and in higher
dimensions even a non-atomic version.
\end{abstract}
\begingroup
\setcounter{tocdepth}{1}
\setlength{\parskip}{0pt}
\small
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\endgroup
\clearpage

\section{The common-input rule}\label{sec:intro}

Let $(W_i)_{i\in\Z}$ be any stationary ergodic process on a finite
alphabet $\cA$, with law $p$. Give each letter a map
\[
 F_a(x)=b_a+2^{-\tau_a}O_a x,\qquad x\in\R^d,\quad
 0<\tau_a<\infty,\quad O_a\in\OO(d).
\]
Write $F_{uv}=F_u F_v$ in order of composition, $T_w=\sum_{a\text{
 in }w}\tau_a$ with multiplicities, and $O_w$ for the corresponding
orthogonal product. Put
\[
 A=W_{[0,n)},\qquad \chi=\E\tau_{W_0},\qquad
 Y_i=\lim_{m\to\infty} F_{W_{[i,i+m)}}(0),\qquad
 \mu=\Law(Y_0),\quad s=\dim\mu .
\]
We use base two for logarithms and information. By Feng and
Hu~\cite[Theorem 2.8]{FH}, $\mu$ is exact dimensional. The quantity
$s$ is the common almost sure local dimension. We impose no
independence, mixing or separation assumption.

Fix a real number $M$ strictly greater than
$\max_a|b_a|/(1-\max_a 2^{-\tau_a})$, with $M\ge1$, and put
$K=[-M,M]^d$. Thus the points $Y_i$ lie in the Euclidean ball of
radius $M$. For $0\le j\le d$ an integer, call a set $C$ of
length-$n$ words \emph{admissible at rank $j$} if
\begin{equation}\label{eq:common}
 \exists x\in K\qquad \dim\aff\{F_w(x):w\in C\}\le j .
\end{equation}
Both the input and the plane may depend on $C$. Define
$H_{n,j}(0)$ to be the minimum of $H(\cC(A))$ over partitions
$\cC$ of the positive-probability words into admissible classes.
Here $\cC(A)$ denotes the class containing $A$. For $\epsilon>0$,
define $H_{n,j}(\epsilon)$ by allowing the images of the common
input to have distance at most $\epsilon$ to an affine $j$-plane.
All these are finite optimization problems given the word law and
the maps. Equal maps may always be combined first. Indeed, random
assignment of a single map to the classes that use it can be made
deterministic without increasing entropy, by concavity and the
hereditary nature of the constraint.

\begin{theorem}[Finite-word dimension formula]\label{th:main}
Suppose the linear parts have real algebraic entries. Translations
may be arbitrary. Then
\begin{equation}\label{eq:answer}
 s=\lim_{n\to\infty}\ \min_{0\le j\le d}
        \left(j+\frac{H_{n,j}(0)}{n\chi}\right).
\end{equation}
For arbitrary real entries the same formula holds with
$H_{n,j}(2^{-Dn})$ in place of $H_{n,j}(0)$ for every fixed
$D\ge\chi$. In both assertions a single rank $v$, independent
of $D$ and $M$, gives an ordinary limit equal to $s$. The answer is
unchanged if the rank is chosen separately for each class and $j$
in the objective is replaced by its expectation.
\end{theorem}

There is also a version using counts at any fixed success probability.
For $0<\alpha<1$, let $N_{n,j}(\epsilon,\alpha)$ be the least number
of admissible classes at tolerance $\epsilon$ whose union has
probability at least $\alpha$. Overlapping classes can be disjointified.
\begin{corollary}[Covering a fraction of the word law]\label{cor:cover}
In each assertion of \cref{th:main} with fixed rank per partition
one may replace $H_{n,j}(\epsilon)$ by $\log N_{n,j}(\epsilon,\alpha)$.
The same optimizing rank $v$ works for every $\alpha$.
\end{corollary}

The entropy rates
\[
 R=\lim_n n^{-1}H(F_A),\qquad R_O=\lim_n n^{-1}H(O_A),\qquad
 h=\lim_n n^{-1}H(A)
\]
exist by subadditivity. Equality in the first entropy means equality
of the maps on the entire space. Always $R_O\le R\le h$ and
$s\le\min(d,R/\chi)$. In dimension one the derivative of $F_A$
takes only polynomially many values. Within each fixed derivative,
agreement at one point is equality of maps. Thus for algebraic
linear parts on the line \cref{th:main} gives
$s=\min(1,R/\chi)$. For arbitrary real similarities it gives the
reduction to agreement at \emph{each fixed exponential precision}.
It leaves open the passage to exact equality on the line in this
generality.

\subsection{Which part of a map has to be read?}

Put $\cP_i=W_{(-\infty,i)}$, $\cP=\cP_0$ and
\[
 L_i=\aff\supp\Law(Y_i\mid\cP_i),\qquad U_i=\dir L_i .
\]
Here $\dir L$ is the linear subspace parallel to the affine
space $L$. Write $\Pi_B$ for orthogonal projection onto a
linear subspace $B$, and $\pi_B=I-\Pi_B$ for projection off it.
We work with stationary lifts, which attach a subspace $B_i$
of constant dimension to the letters so that
$B_i=O_{W_i}B_{i+1}$ and the joint law is stationary. Random
choices are allowed. Set $B=B_0$, $U=U_0$. Define
\begin{equation}\label{eq:rho}
 \rho(B)=\lim_n\frac1n H(\Pi_B F_A\mid B).
\end{equation}
The labels are the actual affine maps, with the plane given.
The limit exists by subadditivity. The projected map of a prefix
of length $n$ specifies $B_n$ as the orthogonal complement of
the kernel of its linear part. Thus the full projected product
is determined by this map and the next product projected onto
$B_n$. Use the chain rule, discard other information when
bounding the second entropy and use stationarity.

A lift $J$ is \emph{saturated} if
$\chi^{-1}I(W_0;\pi_JY_0\mid\cP,J)=s-\dim J$.
There is a unique largest such lift $V$ in the sense of
{\hyperref[prop:maximal]{Proposition~\ref*{prop:maximal}}}, and $V\subseteq U$. We write
\[
    u=\dim U,\quad v=\dim V,\quad B_* = U\ominus V=U\cap V^\perp.
\]
The data $U,V$ are functions of the past, and also of the future.

\begin{theorem}[Exact projected maps]\label{th:visible}
For algebraic linear parts and arbitrary translations, $U,V$
are countably valued, and
\begin{equation}\label{eq:visible}
 s=v+\frac{\rho(B_*)}{\chi}
  =\min_{B\subseteq U}\left(u-\dim B+\frac{\rho(B)}{\chi}\right).
\end{equation}
The minimum is over stationary lifts. If $d-u\le2$ or $R_O=0$,
we also have
\begin{equation}\label{eq:whole}
 s=v+\frac{\rho(V^\perp)}{\chi}
    =\min_B\left(d-\dim B+\frac{\rho(B)}{\chi}\right)
\end{equation}
with unrestricted stationary lifts in the last minimum.
In particular the additional hypothesis for \eqref{eq:whole}
holds if $s>d-3$.

For general real coefficients, \eqref{eq:visible} holds with
$\rho(B)$ replaced by
$\liminf_n n^{-1}H([\Pi_B F_A]_{\ceil{Dn}}\mid B)$ for any
fixed $D\ge\chi$, using the dyadic cell of the coefficient
vector. At $B_*$ this is an ordinary limit.
\end{theorem}

Thus \eqref{eq:answer} uses no stationary subspaces in the test,
whereas \eqref{eq:visible} identifies a specific part of the
actual maps. These formulas permit dependence even when the
information shared across a cut is infinite. The distinction
between \eqref{eq:visible} and \eqref{eq:whole} is necessary in
general, as shown below.

\begin{theorem}[Three dimensions]\label{th:three}
In $\R^3$, for algebraic linear parts, arbitrary translations
and $R_O>0$, either $\mu$ is
purely atomic or
\[
                         s=\min(3,R/\chi).
\]
The atomic alternative has $s=0$. In that alternative the points belong almost
surely to the countable vector space over the coefficient number
field generated coordinatewise by the translations.
\end{theorem}

\begin{theorem}[Invisible rotation entropy]\label{th:examples}
For every $d\ge3$ there is a finite rational system, with all ratios
$1/5$ and rotations generating a dense subgroup of $\SO(d)$, and
a stationary ergodic source positive on all cylinders, such that
\[
          R_O=R=h>d\log 5,\qquad s=0 .
\]
The attractor contains an open set. One may take $\mu$ purely
atomic and arrange arbitrarily fast exponential absolute regularity,
arbitrarily small mutual information between the halves, and a density
of their joint law relative to the independent product in every
$L^q$, $1\le q<2$. The exponent $2$ is impossible in this setting.
For $d\ge4$ there are also non-atomic examples with the displayed
rates and dimension, without the absolute continuity requirement.
\end{theorem}

\subsection{Background and the route to the formula}

Feng and Hu express dimension through information in an exact
point. Our aim is to use only the maps and the probabilities at a
single word length, with no conditional laws of the limiting point
in the formula. For the line, Jordan and Rapaport~\cite{JR} treat
ergodic measures under exponential separation. The real
self-similar measure theorem of Kittle and Kogler~\cite{KK} treats
independent digits without this separation. For stationary scalar
systems the formula in~\cite{Real} already permits arbitrary
translations for algebraic ratios or absolute ratios that are
powers of one base. See also~\cite{Slices}
for the higher-dimensional self-similar problem, and
\cite[Theorems 1.3.1 and 1.3.2]{Stationary} for stationary results
using one direction or the other of absolute continuity at a cut.
With an actual joint law dominated by the independent product, the
two halves may already have countably many common states. Here the
halves may have a continuous common variable, or be singular for
other reasons. In particular the argument cannot charge the full
mutual information across a cut.

Our companion manuscript~\cite{Rank} gives a countable rank
formula for smooth readings. Here we only need some of its
information estimates and the conditional nonconcentration
argument. We include proofs of the necessary facts, with special
attention to the version under a fixed history. A key object is
a kernel $J$ that is strict in both directions. Shrinking it must
increase the observed rate, and enlarging it cannot lose a full
dimension per added dimension. We show that in the fully algebraic
system \emph{every} such kernel is defined over the coefficient
field. The proof has two steps.

First, a rectangular affine map from the terminal affine span
to the initial quotient can be recorded to any fixed exponential
precision at the cost of the point in the quotient. Two samples
from one parameter cell would otherwise give a local translation
of the same output law. A one-step crossing estimate forces a
full dimension there, incompatible with strictness. We use an
additional original trajectory at a later cut. The rectangular
map need not be injective.

Second, close maps give relative isometries satisfying a common
approximate linear system. Each exact solution conserves a
quadratic expression on the orbit. Relative to the observed point,
the original parameter label now has only sublinear entropy.
We can therefore test all these expressions on a common large
set and identify the missing kernel arithmetically. Applying the
argument in a system of algebraic copies handles arbitrary real
translations. The final step recovers a common input by linear
elimination and exact projected maps by orthogonality.

\section{Information with moving directions}\label{sec:information}

All conditional distributions use standard Borel models. We write
$\cP_i$ for the complete letter past $W_{(-\infty,i)}$ and also
for the sigma field it generates, with $\cP=\cP_0$. We denote the
left shift by $\sigma$. A conditional entropy given general data
is always averaged over those data unless a particular conditional
law is specified. In particular, conditional entropies of labels
depending on a given past can be finite even if the labels have a
non-discrete marginal law.

\subsection{Cells, information and cuts}

We write $[z]_m$ for the cell of side $2^{-m}$ containing $z$, in
the ambient coordinates and with a fixed half-open convention.
The grid can have a specified offset. When a sequence is nested,
the same offset in ambient units is used at every level. A matrix
is read entry by entry. For projections or affine subspaces we can
use ambient cells even when the conditional law is supported on a
lower-dimensional set.

If, given some data, a cell determines another to within $B$
possibilities, the second has at most $\log B$ extra entropy.
We will also use this for realized information, denoted by
$\mathcal I(U\mid Z)=-\log p(U\mid Z)$ at the sampled value of a
discrete label $U$. With at most $B$ possibilities each way,
\[
 \E\abs{\mathcal I(U\mid Z)-\mathcal I(V\mid Z)}
 \le H(V\mid U,Z)+H(U\mid V,Z)\le2\log B .
\]
Forgetting additional data $L$ changes the information by
$\log(p(U\mid Z,L)/p(U\mid Z))$. The negative tail at $-b$ of this
logarithm has probability at most $2^{-b}$, by summing conditional
probabilities. Thus its absolute first moment is at most
$I(U;L\mid Z)+2/\ln 2$. These estimates apply under any of the
laws used below.

Exact dimensionality and bounded support give
\begin{equation}\label{eq:base-info}
 \frac{\mathcal I([Y_0]_m)}m\longrightarrow s\quad\text{in } L^1 .
\end{equation}
Indeed the containing cell lies in a ball of comparable radius.
The reverse comparison with the mass of the ball loses a random
factor with logarithm of bounded positive mean, since the ball is
in a bounded list of neighboring cells and the ratio of the sum
of their masses to the sampled mass has bounded mean. This proves
convergence in probability. A label taking at most $C2^{dm}$
values has information tail at $dm+b$ at most $C2^{-b}$, giving
uniform integrability after division by $m$.

The exact rate of a word given its entire past is $H(A\mid\cP)=nh$,
by the chain rule and stationarity. In particular
\begin{equation}\label{eq:cut}
 I(A;\cP)=o(n),\qquad
 I(A;W_{[n,n+L)}\mid\cP)
 \le H(W_{[n,n+L)})-Lh=o(n)\qquad (0\le L\le Cn).
\end{equation}
The second bound is uniform for each fixed $C$ by the definition
of entropy rate. A finite block of $O_D(n)$ letters starting at $n$
specifies $X=Y_n$ to within $O(2^{-Dn})$, as $\min_a\tau_a>0$.
Consequently
\begin{equation}\label{eq:last-cut}
 I(A;[X]_{\ceil{Dn}}\mid\cP)=o(n)
\end{equation}
for every fixed $D>0$. We never replace this last grid by the
complete future in the conditional mutual information. Likewise
$I(\cP;[Y_0]_m)=o(m)$.

\subsection{Stationary lifts}

For a subspace $U$ write $\Pi_U$ for its orthogonal projector and
$\pi_U=I-\Pi_U$ for the projection off it. A stationary lift of
rank $j$ is an invariant law with marginal $p$ for the homeomorphism
\[
       (W,U)\longmapsto(\sigma W,O_{W_0}^{-1}U)
       \quad\text{on}\quad \cA^\Z\times\Gr(j,d).
\]
We allow several subspaces transported together. Write $U_i$
for the subspace at time $i$, so $U_i=O_{W_i}U_{i+1}$.
Invariant lifts of fixed ranks form a compact set. We can impose
closed incidence conditions between the subspaces.

\begin{lemma}[The future kernel]\label{lem:lift}
In any such lift the tuple of subspaces at time zero is independent
of the future conditional on $\cP$. It is also independent of the
past conditional on the complete future.
\end{lemma}
\begin{proof}
View the tuple of projection matrices as a vector $B_i$ in a
Euclidean space. For $i\ge0$, $B_0$ is obtained from $B_i$ by a
$\cP_i$-measurable orthogonal transformation. Hence for every
integer $a\ge1$
\[
 \norm{\E(B_0^{\otimes a}\mid\cP_i)}_{L^2}
 =\norm{\E(B_i^{\otimes a}\mid\cP_i)}_{L^2}
 =\norm{\E(B_0^{\otimes a}\mid\cP)}_{L^2}.
\]
The nested conditional expectations have equal norms, so are equal.
Their limit conditions on all letters. Polynomials in the entries
determine probability measures on this compact set. This proves
the first assertion, and reversal of the filtration, transporting
backward from negative times, proves the other.
\end{proof}

Define a number for the lifted law $\lambda$ by
\begin{equation}\label{eq:number}
 \chi s_U=I_\lambda(W_0;\pi_{U_0}Y_0\mid\cP,U_0)
       =h-H_\lambda(W_0\mid\cP,U_0,\pi_{U_0}Y_0).
\end{equation}
We sometimes write $s(\lambda)$ for $s_U$. Other subspaces of a
joint lift can be included in both conditioning fields without
changing the number. Given $U_0$ and the letters up to $i$, the
observation $\pi_{U_0}Y_0$ and $\pi_{U_i}Y_i$ determine each other
by an affine similarity of their respective quotient spaces. Thus
\begin{equation}\label{eq:chain-obs}
 I_\lambda(A;\pi_{U_0}Y_0\mid\cP,U_0)=n\chi s_U .
\end{equation}
The full collection of exact subspaces at time zero in a joint
lift can again be supplied. Indeed the already revealed letters
transport that collection bijectively to time $i$.

Here and below averages over ergodic components preserve the number
$s_U$ at fixed rank. To see this without assuming a finite component
partition, observe that the conditional law of the future given
$(\cP,U_0)$ is the same past kernel of $p$ under each lift. The
one-letter information from this kernel and a specified projection
is a bounded measurable function of $(\cP,U_0)$, whose expectation
is $\chi s_U$. Measurability follows, for example, by using increasing
dyadic observation fields. Ergodic components project to $p$ almost
surely by ergodicity of $p$.

\subsection{Adaptive lower bound}\label{subsec:adaptive}

We will transport a distinguished stationary ergodic lift $J$ as
well as a potentially nonstationary subspace $H$. The case
$J=0$ is included. Let
$K_i=p(W_i\in\cdot\mid\cP_i)$, using consistent versions over
all finite prefixes of almost every past. Write $\lambda$ for
the joint law of the letters and $J$.

\begin{lemma}[Adaptive projection]\label{lem:adaptive}
For $m\to\infty$ let $q_m$ be a law of $(W,J,E)$, including
extra data $E$. Let $H$ of fixed rank be determined by
$(\cP,J,E)$. Transport $J,H$ by the same rotations. Suppose
for every fixed $b>0$,
\begin{equation}\label{eq:budget}
 \sum_{0\le i<bm}\E_{q_m}\KL\big(
 q_m(W_i\mid\cP_i,J_i,E)\,\big\|\,K_i\big)=o(m).
\end{equation}
Put $a_m=\floor{m/\chi}$. Assume
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item the laws of $(\sigma^i W,J_i)$ averaged over $0\le i<a_m$
converge weakly to $\lambda$,
\item $a_m^{-1}\sum_{i<a_m}\E_{q_m} H(K_i)\to h$,
\item $q_m\{T_{W_{[0,\floor{(1-\eta)a_m})}}>(1-\eta/2)m\}\to0$
for every $0<\eta<1$.
\end{enumerate}
For example (i)--(iii) hold if the $(W,J)$ marginal is bounded by
a fixed multiple of $\lambda$, by ergodicity. Take a subsequence
on which the analogous average including $H_i$ converges to
$\xi$. Then $\xi$ is a stationary joint lift with the specified
$J$ marginal and
\begin{equation}\label{eq:adaptive}
 \liminf_m m^{-1}H_{q_m}([\pi_HY_0]_m\mid\cP,J,E)
                                      \ \ge\ s_H(\xi).
\end{equation}
Any containment of the two subspaces is retained.
\end{lemma}

\begin{proof}
Invariance follows by telescoping against continuous tests.
Containment is closed. Put $Z_m=[\pi_HY_0]_m$. Bound its
conditional entropy below by its conditional mutual information
with the first $a_m$ letters, expanding by letters. In the first
terms we have
\[
 \frac1{a_m}\sum_{i<a_m}H_{q_m}(W_i\mid\cP_i,J_i,E)=h+o(1)
\]
by Pinsker's inequality, uniform continuity of finite entropy,
\eqref{eq:budget} and (ii). The histories $(\cP_i,J_i)$ are
equivalent to $(\cP,J,W_{[0,i)})$.

For the subtracted terms use a predictor of $W_i$ given finitely
many previous letters, $H_i$ and $\pi_{H_i}Y_i$, with continuous
probabilities bounded away from zero. Given the available past,
$J_i,E,Z_m$, the first two inputs are known. Inverting the
projected prefix similarity at the cell center gives the last
one to $O(2^{-\eta m/2})$ when the elapsed time is at most
$(1-\eta/2)m$. For $i<(1-\eta)a_m$ the probability of failure
is $o(1)$ uniformly by (iii). Use uniform predictions on failure
and in the last fraction $\eta$. The average subtracted entropy
is at most the average expected log loss. In the limit the latter
is bounded by the exact-input log loss under $\xi$ plus $O(\eta)$,
since all the exact inputs are continuous in the transported
coordinates. Let $\eta$ tend to zero for each predictor.

The infimum of these losses is
$H_\xi(W_0\mid\cP,H,\pi_HY_0)$. Indeed finite pasts exhaust
$\cP$ by martingale convergence. At fixed length, mix optimal
measurable predictions slightly with the uniform law, approximate
the entries in $L^1$ by continuous functions on a compact region,
clip and normalize. Use \eqref{eq:number} to conclude.
\end{proof}

In particular the projection rate is lower semicontinuous in the
stationary lift of fixed rank: it is $h/\chi$ minus the infimum
of continuous expected losses divided by $\chi$. The sum in
\eqref{eq:budget} through any given length is the mean divergence
of the conditional word law from the original kernel given
the past, by the chain rule. Giving a discrete label increases
this by at most its conditional entropy. Giving an event costs at
most one bit, so retaining a fraction of probability at least
$\theta>0$ costs at most the old divergence plus one, divided
by $\theta$. Further samples drawn independently of the original
trajectory given the data already supplied add no cost. We may
mix different experiments using the same reference kernels by
including their indices in the data.

\begin{proposition}[Projection information]\label{prop:cells}
For any stationary lift,
\begin{equation}\label{eq:cell-projection}
 H([\pi_{J}Y_0]_m\mid\cP,J)=m s_J+o(m).
\end{equation}
For an ergodic lift the realized cell information divided by $m$
converges almost surely to $s_J$, and the same normalized entropy
limit holds under the conditional probability given almost every
fixed $(\cP,J)$. In particular $s_{\{0\}}=s$.
\end{proposition}
\begin{proof}
For an ergodic lift the realized informations of a length-$l$
word given $(\cP,J)$ and given $(\cP,J,\pi_JY_0)$ have almost
sure limits per letter $h$ and $h-\chi s_J$. By transport, they
are sums of stationary one-letter informations as in
\eqref{eq:chain-obs}. Fix $0<\eta<1$ and write $Z_m=[\pi_JY_0]_m$.
Any conditional subprobability code $q$ for a discrete label $C$
with given data $D$ satisfies
\begin{equation}\label{eq:code}
 \PP\{\mathcal I(C\mid D)>-\log q(C\mid D)+b\}\le2^{-b}
\end{equation}
by summation.

Take $l=\ceil{(1+\eta)m/\chi}$. The elapsed time is at least
$m$ eventually almost surely. Thus, given the word and the initial data, $Z_m$ eventually
has boundedly many possible values and costs $o(m)$
almost surely by \eqref{eq:code} and Borel--Cantelli. The
realized word information given $(\cP,J,Z_m)$ is at least
the information given $(\cP,J,\pi_JY_0)$ minus $o(m)$,
by using the coarser conditional probabilities as a code with
the exact reading. The chain rule gives upper limit at most
$(1+\eta)s_J$ for the normalized cell information.

For $l=\floor{(1-\eta)m/\chi}$ the elapsed time is at most
$(1-\eta/2)m$ eventually. Given $(\cP,J,Z_m)$ apply any of the
preceding predictors to code the word, using the prefix already
read, with the exact $J_i$ and the point input obtained by
inverting the prefix on the cell center. On unavailable inputs
use arbitrary defaults. By uniform continuity and the ergodic
theorem, the cost per letter tends to the exact expected loss
of that predictor. Use \eqref{eq:code}, Borel--Cantelli and
the infimum, taken over a countable dense family by uniform
approximation at each window and probability floor. The upper
limit of the realized word information per letter given the
grid reading and $(\cP,J)$ is at most $h-\chi s_J$. This gives
the lower limit $(1-\eta)s_J$ for the cell by the chain rule.

Send $\eta$ to zero. Disintegrate the almost sure result and use
the uniform tail bound from bounded support as in
\eqref{eq:base-info}. For a nonergodic lift use affinity:
even the conditional cell laws use the same past kernel in
almost every component by {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}}. The zero-kernel
identity follows from \eqref{eq:base-info} and~\eqref{eq:last-cut}, using
the corresponding bound at time zero.
\end{proof}

\section{The strict kernels and their fibres}\label{sec:directions}

\subsection{Maximality}

A stationary lift satisfies $s_H\ge s-\dim H$ by
{\hyperref[prop:cells]{Proposition~\ref*{prop:cells}}} and {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}} and the number of cells in a bounded
tube parallel to $H$. Call the lift \emph{saturated} when equality
holds. The zero subspace is saturated.

\begin{proposition}\label{prop:maximal}
There is a unique maximal saturated subspace $V=V_0$. It is a
function of the past, and also of the future, with stationary
translates $V_i=O_{W_i}V_{i+1}$. Write
\[
 v=\dim V,\qquad s_V=s-v .
\]
Every saturated lift is supported on subspaces contained in $V$.
If $v<d$, there is a $\delta>0$ such that for all stationary lifts
containing $V$ with rank $v+r>v$,
\begin{equation}\label{eq:gap}
                              s_H\ge s_V-r+\delta .
\end{equation}
\end{proposition}
\begin{proof}
For two subspaces in a joint stationary lift with constant
intersection rank,
\[
                      s_{H+J}+s_{H\cap J}\le s_H+s_J.
\]
Indeed condition on the past and both subspaces as allowed by
{\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}}. At level $m$, either projection determines
the projection off the sum to boundedly many cells. Together
they specify the projection off the intersection through a
linear inverse on the orthogonal complement of the intersection.
The cost of this inverse is bounded for each fixed pair, though
the bound can depend on its nonzero angles. It is also at most
$O(1+m)$ by bounded support, hence is $o(m)$ in expectation by
dominated convergence after division by $m$. Apply the entropy
chain rule, using
$I(B;C)\ge H(D)-H(D\mid B)-H(D\mid C)$ also conditionally,
then {\hyperref[prop:cells]{Proposition~\ref*{prop:cells}}}. This proves the inequality.

For two saturated lifts take a relatively independent joining
over the entire letter sequence. It is stationary, since the
conditional kernels given all letters are transported by the
invertible shift. In almost every ergodic component both marginal
lifts are saturated by the lower bound and affinity in the
component decomposition. The inequality just proved and the
dimension identity for a pair of subspaces show that their sum is
also saturated there. Choose any saturated lift of maximal rank
and join it with itself. The two subspaces must coincide almost
surely. Their conditional law given all letters is therefore a
point mass. By {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}} it is already a point mass given
either half. Joining with any other saturated lift proves
containment and uniqueness. Finally the lifts containing $V$ of
any fixed rank form a compact family, by including the graph
coordinate of fixed marginal law and imposing the closed
containment constraint. Lower semicontinuity and maximal rank
give a strict gap on each nonempty family. There are finitely
many ranks.
\end{proof}

\begin{definition}
Call an ergodic lift $J$ \emph{strict} if in every stationary
joint lift with that marginal and a subspace $H$ of fixed rank,
\begin{align}
 H\subsetneq J&\quad\Longrightarrow\quad s_H>s_J,\label{eq:down}\\
 H\supsetneq J&\quad\Longrightarrow\quad
      s_H>s_J-(\dim H-\dim J).\label{eq:up}
\end{align}
Containments are almost sure. Each strict inequality has a
uniform positive margin at this fixed $J$ law by compactness
and lower semicontinuity as in {\hyperref[prop:maximal]{Proposition~\ref*{prop:maximal}}}.
\end{definition}

In particular $V$ is strict, by saturation and \eqref{eq:gap}.
One additional construction will be useful. Suppose an ergodic
lift $S$ satisfies \eqref{eq:up} with $S$ in place of $J$. Choose
a joint lift with $J\subseteq S$, $s_J=s_S$ and $\dim J$ as
small as possible. It can be taken ergodic, since the given
marginal is ergodic and the equality holds componentwise by
monotonicity and affinity. Then $J$ is strict. Indeed one may
join any proposed extension of $J$ to $(S,J)$ conditionally
independently over the letters and $J$. A violation of
\eqref{eq:down} contradicts minimality. For \eqref{eq:up} pass
to ergodic components, which preserve the $(S,J)$ law.
If $H+S=S$ then $s_H\ge s_S$. Otherwise
\[
 s_H\ge s_{H+S}>s_S-(\dim(H+S)-\dim S)
                 \ge s_J-(\dim H-\dim J).
\]
Integrate to get strictness even for nonergodic extensions.

\subsection{The spans at a cut}

\begin{lemma}\label{lem:span}
The affine spaces $L_i$ from \cref{sec:intro} have constant
dimension $u$ almost surely and satisfy $F_{W_i}L_{i+1}=L_i$.
Their directions form a strict lift $U$ of rate zero, and $s\le u$.
For any strict lift $J$,
\begin{equation}\label{eq:contained}
 J\subseteq U,\qquad
 \aff\supp\Law(Y_0\mid\cP,J,\pi_JY_0)=\pi_JY_0+J .
\end{equation}
In particular $s=0$ if and only if $u=0$.
\end{lemma}

\begin{proof}
We use two possible histories at time $i$:
$(\cP_i,J_i)$ and $(\cP_i,J_i,\pi_{J_i}Y_i)$.
In either case appending the next letter gives exactly the
next history by transport. The direction of the conditional
affine span is the image of the covariance matrix and the mean
lies in the span, which proves measurability. The image of
the next span lies in the current one by conditional mixing
over the next letter. Stationarity gives equality of dimensions
and hence of the spaces after transport, and ergodicity gives
constant dimension.

In the first case the conditional law is the one given the past
alone. Thus $U$ is a graph lift with rate zero, being the
direction of the span. Conversely, if $s_H=0$, \eqref{eq:chain-obs}
shows that $\pi_HY_0$ is independent of the entire future
given $(\cP,H)$. As it is determined by the future and $H$,
it is already known given $(\cP,H)$. Thus $U\subseteq H$.
This proves strictness for $U$ and the last assertion. Counting
grid cells in a bounded subset of $L_0$ gives $s\le u$.
If $J$ is strict, $J\cap U$ has the same observation rate as $J$
since the two projections have the same fibres on $L_0$.
Use {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}} and \eqref{eq:down} to get $J\subseteq U$.

In the second case denote the span direction by $H\subseteq J$.
It is a stationary lift known from the full sequence and $J$.
By {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}} applied to the joint tuple it is therefore
known given $(\cP,J)$. Given also $\pi_JY_0$ the span specifies
$\pi_HY_0$. Hence $s_H=s_J$, which forces $H=J$ by strictness.
\end{proof}

\subsection{One large set for all quadratic tests}

Fix a strict lift $J$ with joint law $\lambda$. Write $Z_0=\pi_JY_0$.
Use an orthonormal basis of $J$ chosen measurably, and take
the coefficients of polynomials on $J$ in these coordinates.

\begin{proposition}\label{prop:quadratic}
For any $\gamma>0$, there are increasing events $G_m$ of
probability tending to one, a $c>0$ and an $m_0$ such that for
almost every $(\cP,J,Z_0)$, all $m\ge m_0$ and every polynomial
$Q$ of degree at most two on $J$ with unit Euclidean coefficient
norm,
\begin{equation}\label{eq:sublevel}
 \PP(G_m,\ |Q(\Pi_JY_0)|\le 2^{-\gamma m}\mid\cP,J,Z_0)
                                          \le2^{-cm}.
\end{equation}
No rate of convergence of $\PP(G_m)$ is assumed.
\end{proposition}

\begin{proof}
For $J=0$ this is immediate. Otherwise use the second history
of {\hyperref[lem:span]{Lemma~\ref*{lem:span}}}. Almost surely its conditional law gives zero
mass to every proper $C^1$ hypersurface in the stated affine span.
Here is a proof with the quantifiers in this order. At a set of
histories of positive probability the least positive eigenvalue
of conditional covariance is bounded below by a fixed $\kappa>0$.
On this set a $\delta$-neighborhood of any relative affine
hyperplane has mass at most $1-\delta$ for some fixed $\delta>0$:
otherwise the variance along its unit normal would be at most
$\delta^2+O(\delta)$ by boundedness. Almost every trajectory
visits these histories infinitely often. Fix an initial history
under which this recurrence holds almost surely and the finite
prefix updates are valid. If any hypersurface has positive
conditional mass, use a chart of positive mass. On almost every
path landing in it the conditional mass of that chart after a
length-$l$ prefix tends to one, by martingale convergence. Inside
the prefix image of the bounded tail the chart is within
$o(2^{-T_{A_l}})$ of the tangent hyperplane at the sampled point,
where $A_l=W_{[0,l)}$. Pulling back contradicts the visits just
proved. This works for a chart chosen after fixing the history.

Every nonzero quadratic polynomial has zero set covered by
countably many such charts, using a nonzero first derivative
or, at a singular zero, the zero set of a linear first derivative
with nonzero gradient. Thus the minimum of the conditional
second moment over the compact unit coefficient sphere is
strictly positive almost surely. This minimum is measurable by
a countable dense test. On a positive-probability set of
histories it is bounded below. On these good histories, by
boundedness, all the unit polynomials have conditional probability
at least $\eta$ of absolute value greater than $2\eta$, for
some fixed $\eta>0$.

Transport the polynomial at time zero along a prefix to the
current $J_i$ coordinates. The substitution is a similarity with
bounded translation and ratio $2^{-T_{A_i}}$, so its coefficient
norm is at least $c_1 2^{-2T_{A_i}}$ by the inverse substitution.
Choose $\beta>0$ with $2\beta\max_a\tau_a<\gamma$. At a good
time $i<\beta m$, for all sufficiently large $m$, the sublevel
event requires the renormalized polynomial to have absolute
value at most $\eta$. The conditional probability of the next
$l$-blocks which could allow this is at most $1-\eta$ for a
fixed $l$. Indeed the point diameter in a block is
$O(2^{-l\min_a\tau_a})$, and all normalized polynomials have
uniformly bounded derivatives on the relevant ball. Take $l$
large enough that the oscillation is less than $\eta$.

By ergodicity there are at least $\theta m$ good times below
$\beta m$ eventually, almost surely, for some $\theta>0$.
Let $G_m$ require the corresponding count for all integers
from $m$ onwards. Test the first good time and then the first
one at least $l$ steps after each test, still below $\beta m$.
At every test the time is known before its block is read.
The probability of reaching and passing $j$ tests is at most
$(1-\eta)^j$, by conditioning successively on the disjoint
prefixes at the next test. On $G_m$ at least
$\floor{\theta m/l}$ tests are available. This proves
\eqref{eq:sublevel}. We never condition the tests on $G_m$.
The full set for the conditional laws at all nodes can be
chosen first, because there are countably many prefixes and
the good-history estimates are simultaneous.
\end{proof}

For almost every fixed initial pair $(\cP,J)$, suppose a
discrete label $C_m$ has conditional entropy given $Z_0$ of
$o(m)$ under that fixed law. We may also give an independent
parameter first and read this entropy conditional on it as well.
Then a normalized test chosen from the pair, $Z_0$, the parameter
and $C_m$ has probability tending to zero of meeting the sublevel
bound. Indeed the conditional probability of the sampled label is
below $2^{-cm/2}$ with probability $o(1)$ by Markov's inequality.
Take the union over the at most $2^{cm/2}$ other labels and
use \eqref{eq:sublevel}. The probability of $G_m^c$ under almost
every fixed pair tends to zero by monotonicity.

\section{A rectangular map read from its two ends}\label{sec:test}

Fix an ergodic strict lift $J$ of rate $t=s_J$ with joint law
$\lambda$. Use orthonormal coordinates
$\iota_i(z)=o_i+E_i z$ on the full $L_i$, where $o_i$ is the
point nearest the origin and $E_i$ has $u$ orthonormal columns
spanning $U_i$. Choose $u$ projected standard basis vectors
maximizing the Gram determinant with a fixed tie rule, and
orthonormalize in their order. By compactness the determinant
is bounded below. In each of the finitely many choices the
frame is Lipschitz in the direction projector with a uniform
constant. For $u=0$ use only the origin. Write
$[\iota_i]_m=[o_i,E_i]_m$.

Put $P=(\cP,J)$, $A=W_{[0,n)}$, $T=T_A$, $X=Y_n$,
\begin{align}
 x=\iota_n^{-1}X,\qquad y=2^T\pi_JY_0,\qquad
 g=2^T\pi_J F_A\iota_n,\qquad y=g(x).\label{eq:motion}
\end{align}
The affine map $g:\R^u\to J^\perp$ has linear part
$B=\pi_J O_A E_n$ of norm at most one. The input $x$ is uniformly
bounded. Write $D_i$ for the level-$i$ cell of all coefficients
of $g$, using a fixed nested grid. This cell is determined by $P,A$.
For $N\ge1$ define
\begin{equation}\label{eq:labels}
                   C_N=(T,[\iota_n]_N,D_N).
\end{equation}

\begin{theorem}[Parameter entropy]\label{th:motion}
For any fixed $D>0$,
\begin{equation}\label{eq:motion-main}
            H(C_{\ceil{Dn}}\mid P)=n\chi t+o(n).
\end{equation}
There is also a version with a fixed initial pair. Under the
conditional law for almost every fixed $P$, choose $n$ uniformly
on the integers $[m,2m]$, independently of the trajectory, and
let $N=\ceil{Dm}$. Then
\begin{equation}\label{eq:anchored}
 \begin{aligned}
 H_P(C_N\mid n)&=\chi t\,\E n+o_P(m),\\
 H_P(C_N\mid n,\pi_J Y_0)&=o_P(m).
 \end{aligned}
\end{equation}
The almost sure assertion can be used simultaneously for every
positive integer $D$.
\end{theorem}

\subsection{The two experiments}\label{subsec:pair}

We give a single proof. In the first experiment $n=m$ under
$\lambda$. In the second we fix $P$ as above and include the
independent choice of $n$ in the data. Let $P'=(P,n)$ and
$N=\ceil{Dm}$. During this proof all entropies and probabilities
are under the experiment in use. We record the estimates needed
in addition to the stationary ones.
\begin{align}
 \E|T-n\chi|&=o(m),\qquad
 I(A;\pi_JY_0\mid P')=\chi t\,\E n+o(m),\label{eq:start}\\
 H([\pi_JY_0]_{\floor{n\chi}+l}\mid P')
                    &=t(\chi\E n+l)+o(m)\quad(l=0,N),\label{eq:initial}\\
 I(A;[X]_{N+m}\mid P')&=o(m).\label{eq:end}
\end{align}
Under stationarity these follow from the ergodic theorem,
\eqref{eq:chain-obs}, {\hyperref[prop:cells]{Proposition~\ref*{prop:cells}}} and \eqref{eq:last-cut},
since the added $J$ leaves the future kernel unchanged.
For the second experiment disintegrate the almost sure assertions
in the proof of {\hyperref[prop:cells]{Proposition~\ref*{prop:cells}}} and the time limit. The two
word informations, with and without the exact observation, have
exponential upper tails past $n\log|\cA|$ also under almost every
fixed $P$, by counting possible words. This gives the first two
lines, with the conditional means now as in the theorem.

To verify \eqref{eq:end} under fixed $P$, use $L=cm$ successive
letters $W_{[n,n+L)}$ for a fixed sufficiently large integer $c$.
Their entropy given $P,n,A$ is $Lh+o(m)$, by averaging the
entropies $H(K_i)$ of the actual one-letter kernels over that
interval. Here $\cP_n,J_n$ and $P,A$ give the same data, and
these conditional laws are available for all prefixes outside
one null set of initial pairs. The average converges to $h$
along almost every trajectory by subtraction of the prefix sums
in the ergodic theorem, uniformly for $m\le n\le2m$.
It is bounded, so this holds also for the conditional averages.

Even without $A$ the entropy is at most $Lh+o(m)$. For a fixed
integer $b$ code the interval in $b$-blocks using the unconditional
stationary block probabilities and uniform codes at the two ends.
Average the expected log losses over the $b$ offsets. The
normalized result tends to $H(W_{[0,b)})/b$ by the same interval
argument for the stationary block log loss, bounded on its
finite support. Let $b\to\infty$. Subtraction gives $o(m)$
mutual information with $A$. The block specifies $[X]_{N+m}$
up to boundedly many choices, proving \eqref{eq:end}.

One other consequence of the interval argument will be used.
In the second experiment the expectations of each of a countable
list of fixed bounded measurable tests of $(\sigma^n W,J_n)$
converge to the corresponding $\lambda$ means. This is the
reason for averaging $n$ over an interval. In using this statement
we fix versions of the conditional laws and all the tests
before choosing the full set of initial pairs.

\subsection{Terminal frames and endpoint information}

We have in both experiments
\begin{equation}\label{eq:frame}
                    H([\iota_n]_{N+m}\mid P')=o(m).
\end{equation}
Given $P',A$ draw $b$ independent copies of $X$. The joint
information of their level-$(N+m)$ cells about $A$ given $P'$
is $o(m)$ for fixed $b$: conditional independence bounds it
by $b$ times \eqref{eq:end}. With probability arbitrarily close
to one for large $m$ these samples include a $u$-simplex of
volume at least $1/b$ by taking $b$ large. Indeed the conditional
law given $\cP_n$ spans $L_n$ and any fixed affinely independent
support tuple has independent positive-mass neighborhoods.
The conditional failure probabilities for fixed $b$ are bounded
tests at time $n$. Their stationary means tend to zero as $b$
increases, and the preceding interval argument applies.
For $u=0$ use a single point.

On success give the indices of the simplex and the frame chart
at bounded cost depending on $b$. By inverting the Gram matrix
of the edges on this compact nondegenerate range the samples
determine the frame cell to a bounded list, including $o_n$.
On failure the cost is $O_D(m)$ by boundedness. Since the
frame is a function of $P',A$, removing the samples costs at
most their information about $A$. Divide by $m$ and let $b$
increase, proving \eqref{eq:frame}.

Give $y$ a nested grid with independent uniform offset in
$[0,1)^d$, leaving the $x$ grid fixed. Set
\[
                Z=(P',T,[\iota_n]_{N+m},\text{offset}).
\]
The time takes polynomially many values for given $n$.
We claim
\begin{align}
 I(A;[x]_{N+m}\mid Z)&=o(m),&
 I(A;y\mid Z,[y]_0)&=o(m),\label{eq:inout}\\
 H([y]_l\mid Z)&=t(\chi\E n+l)+o(m)\quad(l=0,N),&
 H(D_0\mid Z)&=t\chi\E n+o(m).\label{eq:initial2}
\end{align}
The first estimate follows from \eqref{eq:end} since $[X]_{N+m}$
and the frame cell determine $[x]_{N+m}$ to a bounded list,
and conditioning on the extra deterministic functions of
$A,P'$ can only decrease its information with $[X]_{N+m}$.
For the second line compare $[y]_l$ with the cells in
\eqref{eq:initial}, with both times supplied. The expected
extra cost in either direction is $O(1+\E|T-n\chi|)=o(m)$.
Adding the extra data to \eqref{eq:initial} costs $o(m)$ by
\eqref{eq:frame}. Since $x$ and the linear part of $g$ are
bounded, $D_0,[y]_0$ determine one another to bounded lists.
Also $H([y]_0\mid Z,A)=O(1)$, and
$I(A;y\mid Z)\le I(A;\pi_JY_0\mid P')$ by known scaling and
the chain rule. Subtract the unit-cell information to obtain
the second estimate in \eqref{eq:inout}.

\subsection{A joint test on the two grids}\label{subsec:tv}

Let $\Delta(E_1,E_2\mid L)$ be the mean total variation distance
of a conditional joint law from its conditionally independent
version with the same marginals. Use the supremum over events.
Changing the full law by $\eta$ in total variation changes
$\Delta$ by at most $4\eta$. Indeed first align the $(L,E_1)$
marginals at cost $\eta$, keeping the old conditional $E_2$
kernel. Changing the latter to the other kernel costs at most
$2\eta$ on average against the new $L$ law, by comparing the
two $(L,E_2)$ marginals after aligning $L$. Apply the triangle
inequality. Adjoining to $L$ a function of $(L,E_2)$ increases
$\Delta$ by at most a factor four, by comparison with the
conditionally independent law, where independence persists.

Fix an integer $K'\ge1$ and set $l=3K'$. Take $i$ uniform on
$6K',\ldots,N-1$ independently. Use the abbreviations
\[
 \begin{gathered}
     Q=[x]_{4K'},\quad B_i=[y]_{i-K'},\quad
     L=(i,Z,D_i),\quad C=(L,Q,B_i),\\
     D^+=D_{i+l},\qquad X^+=[x]_{i+l},\qquad Y^+=[y]_{i+l}.
 \end{gathered}
\]
Limits will be taken first in $m$ for each fixed $K'$, then
in $K'$. Write $o_*(1)$ for a quantity having zero iterated
upper limit in absolute value. For fixed $K'$,
\begin{align}
           \Delta(D^+,Y^+\mid C)&=o_m(1),\label{eq:y-side}\\
           \Delta(D^+,X^+\mid L)&=o_m(1),\label{eq:x-side}\\
           \Delta(D^+,X^+\mid C)&\le o_m(1)+O(2^{-K'}),\label{eq:x-both}\\
           \Delta(D^+,(Q,B_i)\mid L)&\le o_m(1)+O(2^{-K'}).
                                                    \label{eq:remove-parent}
\end{align}
The constants in the $O$ terms are independent of $K'$.
For \eqref{eq:y-side}, fix $i$. Since $D_i,D^+$ are functions
of $A,Z,i$, the conditional mutual information is bounded by
$I(A;Y^+\mid Z,Q,B_i)$ with that $i$. Summing counts each
one-level output increment at most $l+K'$ times. The available
sum of increments is at most
$I(A;y\mid Z,[y]_0)+H(Q)=o(m)$ by \eqref{eq:inout}.
Average and apply Pinsker's inequality. For \eqref{eq:x-side}
telescope in the other variable, using $l<m$:
\begin{equation}\label{eq:reverse}
 \sum_{i=6K'}^{N-1} I(D_{i+l};[x]_{i+l}\mid Z,D_i)
           \le l\, I(A;[x]_{N+m}\mid Z)=o(m).
\end{equation}
Indeed enlarge each input label to the same finest label and
sum the increments in the nested parameter cells.

Next $Q$ is read from $X^+$. Predict $B_i$ from $L,X^+$ by
applying the coefficient cell center in $D_i$ to the center of
$X^+$. Its position error is $O(2^{-i})$, independently of the
output offset. Thus the probability of missing $B_i$ is
$O(2^{-K'})$. Adjoin $Q$ and this prediction to $L$ in
\eqref{eq:x-side} and then replace the prediction by $B_i$.
The two total variation facts above give \eqref{eq:x-both}.
Instead, projecting $X^+$ to the pair consisting of $Q$ and
the prediction, then replacing the latter by $B_i$, gives
\eqref{eq:remove-parent}. No inverse of $g$ is required.

\subsection{The translation forced by two parameter values}

Given $C$, draw two independent copies of $D^+$, independently
of the original trajectory with this conditioning. Use affine
representatives $g_1,g_2$ of the two cells by projecting the
coefficient centers to $J^\perp$ on the output side. Let $b$
be the center of $Q$ and put
\[
                 q=g_2(b)-g_1(b)\in J^\perp,\qquad
                 \nu=\Law(y\mid C).
\]
For almost every fixed $C$ and pair of labels there is a
coupling of $y_1,y_2$, both with law $\nu$, such that except
with probability $\eta$,
\begin{equation}\label{eq:couple}
 |y_2-y_1-q|\le c_0\,2^{-i-l},\qquad
                       \E\eta\le o_m(1)+O(2^{-K'}).
\end{equation}
To see this, for each candidate use the actual input-output pair
conditioned on $C$ and that fine parameter label. Couple the
two inputs through a common fine cell with the $X^+$ law given
$C$, by maximal couplings and \eqref{eq:x-both}. Couple the
outputs to the two desired $\nu$ samples through their fine
cells by \eqref{eq:y-side}. Glue on the shared marginals, using
ordinary conditional laws after coupling the discrete labels.
On success the two actual inputs are within $O(2^{-i-l})$ and
both are within $O(2^{-4K'})$ of $b$. Each representative is
accurate to $O(2^{-i-l})$ on the bounded input region. Their
linear parts differ by $O(2^{-i})$, giving an additional error
$O(2^{-i-4K'})$ when moving their difference to $b$. This proves
\eqref{eq:couple}.

We claim for every fixed $c>0$ that
\begin{equation}\label{eq:tiny}
                      \PP\{|q|\ge c\,2^{-i}\}=o_*(1).
\end{equation}
We give the details also for the fixed-past experiment.

\subsection{A cost at the later cut}

The unconditional bound on the mean output entropy is
\begin{equation}\label{eq:upper-all}
 \E H_\nu([y]_i)\le H([y]_i\mid i,Z,B_i)=tK'+o_m(1)
\end{equation}
at fixed $K'$. Telescope the level increments over $i$ using
\eqref{eq:initial2}. Only $O((K')^2)$ end terms of bounded cost
are missed in the sum.

Suppose \eqref{eq:tiny} fails along some $K'\to\infty$, with
the indicated probabilities at least $\theta>0$ for arbitrarily
large $m$ at each $K'$. Choose such $m$ sufficiently large that
the fixed-$K'$ errors in \eqref{eq:couple} and~\eqref{eq:upper-all} are at most
$2^{-K'}$. We may further increase the required lower threshold
on $m$ at each $K'$ as specified below. Let a retained fraction
have probability bounded below along this sequence and be
determined by $C$, the two labels, and additional independent
offsets. Denote expectation on the fraction by $\E_*$. We show
\begin{align}
 \E_* H_\nu([y]_i)&\ge tK'-o(K'),\label{eq:lower-retained}\\
 \E_* H_\nu([\pi_{\R e}y]_i)&\ge(t-1+\delta)K'-o(K')
                                              \label{eq:lower-transverse}
\end{align}
where $e$ is any unit vector in $J^\perp$ determined by the
retained data. The transverse grid may use a fresh independent
uniform offset. Here $\delta>0$ is the margin in \eqref{eq:up}.
If $J^\perp=0$ then $q=0$ already.

Use the original trajectory as a third sample. On it the law
of $y$ given these data is still $\nu$. Stop at $j$, the first
length from time $n$ at which the sum of the times reaches
$i-K'$. Write $a=n+j$, $O=O_{W_{[0,a)}}$ and give also $j$,
$\cP_a,J_a$. Now
\[
          y=b'+2^{-i+K'+\xi}O\pi_{J_a}Y_a,\qquad
                          -\max_b\tau_b\le\xi\le0,
\]
where $b',\xi,O$ are known. The two cells in the lower bounds
correspond, up to bounded lists, to level-$K'$ readings off
$J_a$ and $H_a=J_a\oplus\R O^{-1}e$, respectively.

Before retention, the branch $n,i,j$ with the shifted past
and $J_a$ gives the true future kernel. The stopping condition
is known from that past and $n,i,j$. In the second experiment
the fixed initial pair is also recovered from these data, and
the conditional updates hold at every positive-probability
finite prefix. All of $L$ is then known after giving the
independent offset. The labels $B_i,Q$ have bounded lists
since $y$ is known to $O(2^{-i+K'})$ and $x$ to
$O(2^{-i+K'})$ as well, with $i-K'\ge5K'$. The auxiliary
samples use only $C$. Thus \eqref{eq:budget} costs $O(1)$
bits for any future length, also after retention.

Here is the verification of (i)--(iii) in {\hyperref[lem:adaptive]{Lemma~\ref*{lem:adaptive}}}
at resolution $K'$. For any nonnegative bounded measurable
test $f$ on the shifted base and $J_a$ the mean before retention
is bounded by
\begin{equation}\label{eq:domination}
             \frac{C_D}{m}\sum_{a=0}^{\ceil{C_Dm}}
                       \E f(\sigma^a W,J_a).
\end{equation}
For each $n$, path and $j$, at most $1+\ceil{\max_b\tau_b}$
values of $i$ give this stop. Sum over the possible $a$, divide
by $N-6K'$ and average over $n$. Retention costs a further fixed
factor. In the first experiment stationarity suffices. In the
second the right hand side, for each fixed test, tends to a
fixed multiple of $\int f\,d\lambda$ by the conditional ergodic
averages.

For precision, at each $K'$ use as tests the absolute deviations
from the $\lambda$ means of the length-$\floor{K'/\chi}$
averages of $H(K_i)$ and the first $K'$ members of a countable
uniformly dense family of continuous tests. For
(iii) use $\max_{0\le r\le\ceil{K'/\chi}}
 |T_{W_{[0,r)}}-\chi r|/K'$, bounded and tending to zero
almost surely by the ergodic theorem. All these tests belong
to a fixed countable family. Require $m$ large enough at each
$K'$ that \eqref{eq:domination} uses the limiting bound plus
$1/K'$ for these finitely many tests. Their fixed-member
stationary deviations tend to zero as $K'\to\infty$. This proves
(i)--(iii) under any retention with probability bounded below.
Apply the lemma at the shifted origin. Containment passes to
all limiting projections. For $H_a$ use \eqref{eq:up}. The extra
conditioning decreased entropy, proving
\eqref{eq:lower-retained} and~\eqref{eq:lower-transverse}.

\subsection{One crossing and recovery of the coefficients}

Retain the proposed event $\{|q|\ge c\,2^{-i}\}$ and put
$e=q/|q|$. In the coupling let $P_1$ be the level-$i$ cell of
$\pi_{\R e}y_1$ using a fresh uniform offset, and $I_1$ the
integer bin of $\langle e,y_1\rangle$ of width $c\,2^{-i}/4$.
Define $P_2,I_2$ in the same way. For large $K'$, except with
mean probability $O_\theta(2^{-K'})$, we have $P_1=P_2$ and
$I_2>I_1$. Indeed the displacement error in \eqref{eq:couple}
has size $O(2^{-i-3K'})$ and the coupling does not use the new
offset.

For fixed data and offset let $r(p)$ maximize the joint mass
at $(p,r(p))$ under this common law. Pointwise,
\[
 \id_{\{I_1=r(P_1)\}}
 \le \id_{\{I_2>r(P_2)\}}-\id_{\{I_1>r(P_1)\}}
       +\id_{\{P_1\ne P_2\text{ or }I_2\le I_1\}} .
\]
A downward threshold crossing necessarily starts above the
selected height. By equality of the laws, the sum of the maximal
joint masses is bounded by the failure probability. Conditional
entropy is bounded below by minus the log of the maximal
conditional mass, averaged over $p$. Jensen's inequality, first
over $p$ and then over the retained data, gives mean conditional
bin entropy at least $K'-O_\theta(1)$. The pair of labels costs
at most the cell of $y_1$ at level $i$ and a bounded list
depending on $d,c$. By \eqref{eq:lower-transverse},
\[
               \E_*H_\nu([y]_i)\ge(t+\delta)K'-o(K').
\]
Pass to a limit of the retained probabilities. If the complementary
fraction has positive limit, use \eqref{eq:lower-retained} on it.
Otherwise nonnegativity suffices. In either case this contradicts
\eqref{eq:upper-all} and proves \eqref{eq:tiny}.

The sampled word itself may now provide the first fine parameter
label since the pair used in \eqref{eq:tiny} was independent
given $C$. Draw a second word $\widetilde A$ conditional only
on $L=(i,Z,D_i)$, independently of the actual trajectory with
this conditioning, and let $\widetilde g$ denote its map.
By \eqref{eq:remove-parent}, replacing the second candidate's
fine parameter label by this one has averaged total variation
cost $o_m(1)+O(2^{-K'})$, even with the actual trajectory
adjoined. Indeed the two conditional draws of the label use
only $C$ and $L$, respectively. Replacing the representatives by
the actual maps costs $O(2^{-i-l})$ at $b$. Replacing $b$ by
$x$ in the difference costs $O(2^{-i-4K'})$. Hence for every
$c>0$, now for $i$ uniform on $0,\ldots,N-1$,
\begin{equation}\label{eq:single}
             \PP\{2^i |g(x)-\widetilde g(x)|>c\}\to0 .
\end{equation}
Indeed, apply \eqref{eq:tiny} with a smaller threshold and
discard the first $6K'$ indices before taking the limits. The
experiment in \eqref{eq:single} no longer involves $K'$.

For affine maps use the maximum absolute coefficient norm.
The map $2^i(g-\widetilde g)$ has norm at most a fixed $c_1$.
Given $P',A,i$, the offset and $\widetilde A$, the law of $x$
is still the original law in its terminal frame given $\cP_n$.
This is where removal of the parent labels matters. For every
$c\in(0,c_1]$ the quantity
\[
      \min_{c\le\norm{f}\le c_1}
        \int\min(1,|f(z)|)\,d\Law(x\mid\cP_n)(z)
\]
over affine maps $\R^u\to\R^d$ is strictly positive almost surely
by compactness and the spanning property. This includes $u=0$,
when only a constant is tested. It is a measurable function of
the terminal past, by a countable dense test. Discard an
arbitrarily small lower tail, using the interval observation of
\cref{subsec:pair} for rational thresholds and rational $c$.
By \eqref{eq:single} and bounded convergence in probability,
\[
                     2^i\norm{g-\widetilde g}\to0
                                \quad\text{in probability}.
\]

For any fixed positive integer $b_0$, predict $D_{i+b_0}$ by
the corresponding cell of $\widetilde g$ and its neighbors.
The list has bounded size independent of $b_0$, with probability
of failure tending to zero. Given $D_i$ there are at most
$2^{d(u+1)b_0}$ subcells. By coding the failure indicator, and
using that the independent prediction cannot reduce entropy,
\[
           \frac1N\sum_{i=0}^{N-1}H(D_{i+b_0}\mid Z,D_i)
                                   \le O_d(1)+o_m(1).
\]
Telescope and let $b_0$ increase after $m$ to get
$H(D_N\mid Z)=H(D_0\mid Z)+o(m)$. Using
\eqref{eq:frame} and~\eqref{eq:initial2} gives
$H(C_N\mid P')=t\chi\E n+o(m)$.
Finally $C_N,P'$ specify $[\pi_JY_0]_{\floor{n\chi}}$
at expected extra cost $O(1+\E|T-n\chi|)=o(m)$ since $x$ is
bounded and $D_N$ includes the translation. By \eqref{eq:initial},
giving the exact observation therefore leaves entropy $o(m)$
in $C_N$. This proves \cref{th:motion}.

One further piece of geometry is already included. Since
$J_n\subseteq U_n$, the linear part $B$ of $g$ satisfies
\begin{equation}\label{eq:terminal-kernel}
        \Pi_{J_n}=E_n (I-B^{\mathsf T}B) E_n^{\mathsf T}.
\end{equation}
Indeed $O_A^{-1}J=J_n$ and $E_n$ is the isometric coordinate
map onto $U_n$. Thus the entire terminal kernel projector is
known from $C_N$ to $O(2^{-N})$ even though $g$ may have a
large kernel.

\section{Arithmetic of the strict kernels}\label{sec:arithmetic}

\subsection{Uniform bounds for linear systems}

Let $\mathbb K\subset\R$ be a fixed number
field containing the algebraic data under consideration, including the contraction ratios and
orthogonal entries, obtained by adjoining finitely many square roots
if necessary. Call coefficients exponentially bounded if a fixed
positive integer to a power $O(n)$ clears all denominators in the
ring of integers and all conjugates have absolute value at most
$2^{O(n)}$. The entries of a word of length $O(n)$ and its inverse
have these bounds, as follows by multiplication in homogeneous
coordinates. So do determinants of fixed size and sums of
exponentially many terms with the same bounds and common
denominator. Every nonzero entry with these bounds has modulus at
least $2^{-O(n)}$ by the field norm. When boundedly many additional
divisions by nonzero entries are used, an integer of size
$2^{O(n)}$ still clears the denominator of each resulting number
by the same norm argument. Its prime factors can then vary.
The upper and nonzero lower bounds persist for each such number.

Here and below the dimension and number of unknowns are fixed.
For matrices with the indicated entry bounds the following
consequences are useful, uniformly in the number of rows.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item A homogeneous system has a basis of solutions over
$\mathbb K$ with the same type of bounds. Its kernel projector
has them as well. The distance of any vector to the kernel is
at most $2^{Cn}$ times the largest absolute row residual.
\item A bounded approximate solution of an inhomogeneous system
with residual at most $2^{-Dn}$ for sufficiently large $D$
implies consistency, and there is a solution within
$2^{-Dn+Cn}$ of it.
\end{enumerate}
In fact choose a maximal nonsingular minor of the coefficient
matrix. Keep the free coordinates and solve in the pivot rows
by determinants. The nonzero lower bound and the fixed sizes
bound the corrections. Use the free unit vectors to form a
kernel basis and the Gram matrix to form its projector.
For (ii) any inconsistency gives a nonzero augmented minor one
size larger. Subtract the approximate linear combination from
its last column: the determinant is now $O(2^{-Dn+Cn})$, which
is impossible. In both statements a factor depending on a
fixed finite list of additional coefficients in $\mathbb K$
may enter the bounds. The slopes of the linear exponents can
be kept independent of that list if only boundedly many such
coefficients occur in each entry using boundedly many field
operations. This follows by keeping the fixed factors in
numerators, denominators and field norms.

\subsection{Conserved quadratics on one class}

\begin{theorem}\label{th:field}
Assume for now that the translations as well as the linear parts
are in $\mathbb K$, enlarged as above. For every ergodic strict
lift $J$ the subspace $J$ is almost surely defined over
$\mathbb K$, that is, has a basis of vectors in $\mathbb K^d$.
This includes $U$ and $V$.
\end{theorem}

\begin{proof}
We may take $0<j=\dim J<d$. Fix a typical initial pair
$P=(\cP,J)$ for {\hyperref[prop:quadratic]{Proposition~\ref*{prop:quadratic}}} and {\hyperref[th:motion]{Theorem~\ref*{th:motion}}} and the prefix
identities. Work in the fixed-pair experiment of
\eqref{eq:anchored}. Use a sufficiently large fixed positive
integer $D$, write $N=Dm$, $\epsilon=2^{-N}$, and fix a
nonempty class of words at the same $n$ with the same label
$C_N$. Include just its words of positive conditional probability.
Select one $w_*$ by a fixed order, abbreviate its terminal origin
by $o_*$, and set
\[
 y_w=F_w(o_*),\qquad y_*=F_{w_*}(o_*),\qquad
 F_w F_{w_*}^{-1}(x)=R_w x+b_w'.
\]
The relative maps are isometries since $T$ is fixed. Put
$S_0=\pi_J$ and $a_0=S_0y_*$. Then uniformly in the class,
\begin{equation}\label{eq:approximately}
       S_0y_w=a_0+O(\epsilon),\qquad
                  S_0R_w=R_wS_0+O(\epsilon).
\end{equation}
For the first assertion use the matching translations of $g$
and the matching terminal origins in $C_N$. For the second
use \eqref{eq:terminal-kernel}: all the projectors onto
$O_w^{-1}J$ agree up to $O(\epsilon)$, and
$R_w=O_w O_{w_*}^{-1}$.

Consider the homogeneous system in a matrix and a vector
\begin{equation}\label{eq:system}
       S R_w=R_w S,\qquad S b_w'=(I-R_w)a\quad(w\text{ in the class}).
\end{equation}
No projector constraints are imposed. Its coefficients have
the height bounds above, with $m$ in place of $n$, uniformly
over the classes. By \eqref{eq:approximately} the pair
$(S_0,a_0)$ has residual $O(\epsilon)$. Thus there is an exact
solution within $2^{Cm}\epsilon$ of this pair. Choose an exact
basis of solutions $(S,a)$ with the stated bounds. In the proof
$C$ may increase a bounded number of times independently of
$D,m,P$ and the class.

Each basis member satisfies the exact identity
\begin{equation}\label{eq:conserved}
            |S y_w-a|^2=|S y_*-a|^2
\end{equation}
since $Sy_w-a=R_w(Sy_*-a)$. On $J$, write the polynomial
\[
              Q(z)=|S(a_0+z)-a|^2-|S y_*-a|^2 .
\]
By \eqref{eq:approximately} and~\eqref{eq:conserved},
$|Q(\Pi_Jy_w)|\le 2^{Cm}\epsilon$ throughout the class.
Call the class bad if at least one basis member gives
$\norm Q>2^{-N/2}$ in coefficient norm. Choose the first
such member if one exists. On the event of this class,
\[
 \left|\frac{Q(\Pi_J Y_0)}{\norm Q}\right|
       \le 2^{Cm-N/2}+C'2^{-m\min_b\tau_b}.
\]
Indeed $Y_0=F_w(Y_n)$ differs from $y_w$ by $O(2^{-T})$.
Use the uniform Lipschitz bound on the bounded region
\emph{after} normalizing the polynomial by its own coefficients.
The right hand side is exponentially small for large fixed $D$.

For the fixed $P$, only $n,C_N$ are needed to select this test.
Use any fixed unit test on classes not declared bad.
By \eqref{eq:anchored}, the cost of $C_N$ after the exact
reading and the independent length choice is $o_P(m)$.
The consequence of {\hyperref[prop:quadratic]{Proposition~\ref*{prop:quadratic}}} thus shows that the
probability of bad classes tends to zero. For example take
$\gamma=\min(1,\min_b\tau_b)/2$ there and then fix $D$ large
enough. In particular we have at least one good class for
every sufficiently large $m$. This last assertion concerns
the \emph{same} initial $J$ in every window.

Stack the matrices $S$ in a solution basis for any good class.
For each member the quadratic part on $J$ is $|Sz|^2$.
It follows that the stacked matrix has norm $O_d(2^{-N/4})$
on $J$. By the linear system bounds, every unit vector of
$J$ is within $2^{Cm-N/4}$ of the common kernel $J^{(m)}$.
Conversely the linear combination approximating $S_0$ vanishes
on $J^{(m)}$, so every unit vector there is within $2^{Cm-N}$
of $J$. For $P=\Pi_J$ and $Q=\Pi_{J^{(m)}}$ use
$P-Q=(I-Q)P-((I-P)Q)^{\mathsf T}$. We get
\[
           \norm{\Pi_{J^{(m)}}-\Pi_J}\le 2^{Cm-N/4}
\]
after increasing $C$. The projector onto $J^{(m)}$ is over
$\mathbb K$ with the exponential bounds above. Distinct such
projectors at $m,m+1$ differ by at least $2^{-C_1m}$, by the
nonzero bound applied to a differing entry. Taking $D$ large
enough in advance, they must agree eventually. Their limit is
$\Pi_J$, which proves the theorem.
\end{proof}

\subsection{Arbitrary translations}

Suppose now that only the linear parts are algebraic. Keep a
number field $\mathbb K$ containing the ratios and orthogonal
entries. Let $c_1,\ldots,c_b$ be a basis over $\mathbb K$ of
the span of the translation coordinates, taking $c_1=1$ alone
if they are all zero. Write $b_a=\sum_l c_l b_{a,l}$ with
$b_{a,l}\in\mathbb K^d$. On $(\R^d)^b$ use the system
\[
 \widetilde F_a(z)_l=b_{a,l}+2^{-\tau_a}O_a z_l,\qquad
             P_c z=\sum_l c_l z_l .
\]
We use tildes for the lifted system. The same letters drive it,
and $P_c\widetilde F_a=F_a P_c$. The map $P_c$ is a scalar
times a coisometry and intertwines the orthogonal actions.
In particular $P_c\widetilde L_i=L_i$ and
$P_c\widetilde U_i=U_i$ by the conditional pushforward.

\begin{proposition}\label{prop:lifted}
For any ergodic strict $J$ there is a joint ergodic lift
with a strict kernel $J'$ of the copied system satisfying
\begin{equation}\label{eq:lifted}
               P_c J'=J,\qquad \widetilde s_{J'}=s_J .
\end{equation}
Thus almost surely $J$ is spanned by vectors whose entries lie
in $\sum_l c_l\mathbb K$. In particular its possible values are
countable, with one countable set working for all sources.
\end{proposition}
\begin{proof}
Put $S=P_c^{-1}J$. The observations off $S$ in the copies and
off $J$ in the original system are equivalent, since their
linear maps on the copies have equal kernels. Conditioning on
$S$ is the same as conditioning on $J$. Every extension of $S$
is the inverse image of an extension of $J$ with the same added
dimension, so $S$ satisfies \eqref{eq:up}. Apply the minimal
rank construction of \cref{sec:directions} within $S$ to get
a strict $J'\subseteq S$ with $\widetilde s_{J'}=s_J$. The
law may be taken jointly ergodic. The transported subspace
$H=P_c J'$ lies in $J$, with constant rank. Observing off $H$
in the original system is a function of the observation off
$J'$ given the kernels. By {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}} the other kernels
can all be supplied. Hence $s_H\le s_J$. By \eqref{eq:down}
this forces $H=J$. Apply \cref{th:field} to $J'$.
\end{proof}

The conclusion for $U$ also follows by applying \cref{th:field}
to $\widetilde U$. In particular for algebraic linear parts
both $U,V$ are countably valued. We do not assert that their
unconditional entropies are finite.

\section{Partitions at a single word length}\label{sec:incidence}

\subsection{The cost of a cover}

Let $\mathcal C$ be any partition as in \cref{th:main}, at tolerance
at most $2^{-n\chi}$, with rank $j_C$ in class $C$.
Put $m=\floor{n\chi}$ and $T=T_A$. Given $\cC(A)$ and $T$, the point $Y_0$
is in a bounded part of a tube of radius $C_d(1+M)(2^{-T}+2^{-m})$
around the selected plane. Indeed the input $X$ and the selected
input both have bounded norm. A covering by $m$-cells needs at
most
\[
                  C\,2^{j_C m+d(m-T)_+}
\]
cells, by using coordinates along and normal to the plane.
Here and below constants may depend on the fixed system and cube.
Taking logarithms and using $\E|T-n\chi|=o(n)$ and $H(T)=O(\log(n+1))$
gives the uniform converse
\begin{equation}\label{eq:converse}
               n\chi s\le H(\cC(A))+n\chi\E j_{\cC(A)}+o(n)
\end{equation}
by \eqref{eq:base-info}. The partition by equal maps at rank zero
gives the earlier upper bound $s\le R/\chi$.

We record a local version of this argument. For any sequence of
admissible partitions of a fixed rank $j$, and every $\gamma>0$,
\begin{equation}\label{eq:lowclasses}
       \PP\{\mathcal I(\cC(A))<(s-j-\gamma)n\chi\}\longrightarrow0.
\end{equation}
More generally, any collection of fewer than
$2^{(s-j-\gamma)n\chi}$ admissible classes of this rank has
vanishing total covered probability. To check this for $s-j>\gamma$,
restrict first to $|T-n\chi|\le\eta n$, then to cells of the true
point with mass at most $2^{-(s-\eta)m}$. Both restrictions
retain probability tending to one by the ergodic theorem and
\eqref{eq:base-info}. The tube bound, even summed over all
polynomially many times, gives a vanishing total mass if
$\eta>0$ is sufficiently small in terms of $\chi,d,\gamma$.
The remaining cases are immediate. There are at most the indicated
number of classes in the event of \eqref{eq:lowclasses}.

\subsection{Removing private information}

We give a deterministic finite bound. The same greedy partition
works for every randomized cover in the lemma. Related one-shot
coding bounds follow from strong functional representation~\cite{LE}.

\begin{lemma}\label{lem:cover}
Let $A$ have finite support of size $r$ and let $\mathcal D$ be
a random subset of that support containing $A$ almost surely.
Assume the possible values of $\mathcal D$ satisfy a hereditary
condition. Repeatedly take a maximum-mass admissible subset of
the remaining support, with any fixed tie rule. The resulting
partition $\cC$ satisfies
\[
 H(\cC(A))\le I(A;\mathcal D)+\log\left(\sum_{j=1}^r 1/j\right).
\]
\end{lemma}
\begin{proof}
Write $p$ for the law of $A$. Let $J(a)$ be the step at which
$a$ is removed, $C_i$ the set chosen at step $i$, padding by
empty sets. All singletons are admissible. For every admissible
$D$, greediness gives
\[
 \sum_{a\in D}p_a J(a)
       =\sum_{i=1}^r p\{a\in D:J(a)\ge i\}
       \le\sum_{i=1}^r p(C_i)=1.
\]
Average this inequality over the marginal law of $\mathcal D$.
For $q_a=\PP(a\in\mathcal D)>0$ we have
$\sum_a p_a J(a)q_a\le1$. Jensen's inequality gives
\[
         \E\log J(A)\le\sum_a p_a\log(1/q_a)\le I(A;\mathcal D).
\]
The last inequality follows by restricting the marginal law of
$\mathcal D$ to the event that the set contains $a$. The conditional
law given $A=a$ is supported there and pays at least $\log(1/q_a)$
in divergence. Code $J(A)$ by weights proportional to $1/j$
for $1\le j\le r$.
\end{proof}
For length-$n$ words the extra term is $O(\log(n+1))$ since
$\sum_{j=1}^r 1/j\le1+\ln r$ and $r\le|\cA|^n$.

\subsection{Classes for a fixed initial pair}

Let $J$ be any ergodic strict lift, $j=\dim J$, $t=s_J$.
In this subsection give the initial pair $(\cP,J)$. We partition
the words of positive probability conditional on the pair. All
statements about entropy of such a partition refer to the random
set of words in the class of $A$, conditional on the given data.
Let $B_J=U\ominus J$.

\begin{proposition}\label{prop:classes}
For arbitrary coefficients and fixed $D>0$, there are such
partitions with conditional entropy at most $n\chi t+o(n)$,
with a common time in each class and the following properties
for all sufficiently large $n$:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item In each class there is a common input in $K$ for which
the $\pi_J$-images of the outputs have diameter at most $2^{-Dn}$.
\item The maps $\Pi_{B_J} F_w$ in the class have coefficient
diameter at most $2^{-Dn}$.
\end{enumerate}
For algebraic linear parts and arbitrary translations both
diameters can be taken zero. In this case one may also arrange
that $U_n,J_n$ are constant in each class.
\end{proposition}

\begin{proof}
For real data group by $C_N$ from \cref{th:motion}, with
$N=\ceil{(D+1)n}$. Take as input the terminal origin $o_n$ of
one representative word. It has norm at most $M$ since the
terminal affine span contains a point in that ball. Changing
from another word's own terminal origin costs $O(2^{-T-N})$
in its image. At their own origins the projected values are
$2^{-T}$ times the translations of $g$, giving (i).
For (ii) write $B$ for the linear part of the rectangular
map \eqref{eq:motion}. The exact identities
\begin{equation}\label{eq:read-visible}
   \Pi_{B_J} O_A=\Pi_{B_J} B E_n^{\mathsf T},\qquad
   \Pi_{B_J} F_A(0)=2^{-T}\Pi_{B_J}g(0)
\end{equation}
follow since $O_A U_n=U$, $E_n E_n^{\mathsf T}=\Pi_{U_n}$
and $o_n\perp U_n$. The cell labels determine the right sides
up to $O(2^{-N})$ at fixed time, proving (ii).

For exactness use the copies and the joint lift $(J,J')$
of {\hyperref[prop:lifted]{Proposition~\ref*{prop:lifted}}}. First give the additional $J'$.
Apply \cref{th:motion} in the copies to $J'$ with a large
fixed integer exponent $D_0$, $N=D_0 n$. The extra $J$ is
a function of $J'$. In addition to $C_N$ in the copies, give
the \emph{exact} spaces $\widetilde U_n,J'_n$. They are
countably valued by \cref{th:field} and stationary in law.
The conditional cost of this addition is $o(n)$: take a
finite list carrying probability $1-\epsilon$, on the rest
give the entire word, then send $\epsilon$ to zero. The
spaces are known given the initial data and the word.
In particular $U_n,J_n$ are fixed in each class.

Restrict first to initial and terminal values of these two
copied subspaces in fixed finite lists, using singletons
otherwise. The omitted mass can be made arbitrarily small,
and $D_0$ will be independent of the lists. Within a class
with these data the matrices
\begin{equation}\label{eq:agree-linear}
             \pi_{J'}\widetilde O_w\Pi_{\widetilde U_n}
\end{equation}
coincide exactly for large $n$. Indeed they have diameter
$O(2^{-N})$ by the linear part of the recorded map multiplied
by the transpose of the terminal frame. Their entries are
over $\mathbb K$, and the nonzero lower bound in
\cref{sec:arithmetic} applies. Here and below the smallest
required $n$ may depend on the finite lists.

Fix a representative $w_*$ of this class. Consider the affine
linear equations
\begin{equation}\label{eq:solve}
       \pi_{J'}(\widetilde F_w z-\widetilde F_{w_*} z)=0
                                  \quad(w\text{ in the class}).
\end{equation}
They have a bounded approximate solution to $O(2^{-N})$:
take any terminal point $z_*$ in the conditional support of
the representative in the copies, so $P_c z_*$ belongs to the
closed ball of radius $\max_a|b_a|/(1-\max_a 2^{-\tau_a})$.
Write $z_*=\widetilde\iota_{n,*}(x_*)$ in its terminal frame.
The same bounded $x_*$ in any other terminal frame gives a point
within $O(2^{-N})$ of $z_*$. Evaluating the recorded maps at
$x_*$ proves the claim. By the inhomogeneous system bound in
\cref{sec:arithmetic} there is an exact solution $z$ within
$2^{-N+Cn}$ of $z_*$. Take $D_0$ large enough that this tends
to zero, and use the strict margin in the definition of $M$.
Thus $x=P_c z\in K$. By \eqref{eq:lifted} and~\eqref{eq:solve} the outputs
$F_w x$ agree modulo $J$. This proves exact (i).

To prove exact (ii) we do not interchange $P_c$ with a projection
onto a conditional span. Instead take any $b\in U_n$ and lift
it to a vector of $\widetilde U_n$. By \eqref{eq:agree-linear}
and $P_c J'=J$ the vectors $O_w b$ agree modulo $J$. On
$U_n^\perp$ they all project to zero under $\Pi_{B_J}$, since
$O_w U_n=U$. Thus $\Pi_{B_J} O_w$ agrees on the entire space.
As the times coincide and the maps already agree after projection
at the common input, their projected translations coincide too.

Finally, the finite lists cost at most the omitted probability
times $n\log|\cA|$ plus a bounded term, in addition to the stated
label costs. Increase the lists sufficiently slowly. To remove
the private $J'$ while still conditioning on $(\cP,J)$ note
that the word law is unchanged by {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}}. For each
pair use the least conditional entropy among partitions satisfying
the asserted conclusions, bounded above by the mean entropy of
the available partitions over $J'$. This choice is measurable:
there are finitely many partitions at fixed $n$, the compact-input
condition is closed at fixed word set as a function of $J$,
and the other tests are measurable. Use a fixed tie order.
\end{proof}

\subsection{Completion of the two formulas}

\begin{proof}[Proof of {\hyperref[th:main]{Theorem~\ref*{th:main}}} and {\hyperref[cor:cover]{Corollary~\ref*{cor:cover}}}]
Apply {\hyperref[prop:classes]{Proposition~\ref*{prop:classes}}} with $J=V$ and use (i). Let
$\mathcal D$ be the random set of words in the class containing
$A$ for its given past. It is admissible with the desired
tolerance and rank $v$. The kernel $V$ is known from the past.
By \eqref{eq:cut},
\[
   I(A;\mathcal D)\le I(A;\cP)+H(\mathcal D\mid\cP)
                    \le n\chi(s-v)+o(n).
\]
We use the set itself, whose meaning is independent of the past. Apply {\hyperref[lem:cover]{Lemma~\ref*{lem:cover}}} to get a fixed partition.
Together with \eqref{eq:converse} this proves the entropy
statements, including the one with variable ranks.

For the counting version the lower bound follows from
\eqref{eq:lowclasses} and finiteness of the ranks. At rank $v$
the realized information in the partitions just constructed,
divided by $n\chi$, has mean tending to $s-v$ and vanishing
negative deviations in $L^1$ by \eqref{eq:lowclasses}. Thus it
tends to $s-v$ in $L^1$. The classes with information at most
$(s-v+\gamma)n\chi$ cover probability tending to one and
are at most $2^{(s-v+\gamma)n\chi}$ in number. Let $\gamma$
tend to zero.
\end{proof}

\begin{proof}[Proof of \eqref{eq:visible} and the real version]
For any stationary lift $B$ the conditional entropy of the
projected map given $B$, exact or at level $\ceil{Dn}$ with
$D\ge\chi$, is at least $n\chi s_{B^\perp}-o(n)$. Indeed give
also the past. The cell of $\Pi_BY_0$ at $\floor{n\chi}$
then costs only $o(n)$ further bits given the map label and
$T$, by the same time estimate as in \eqref{eq:converse}.
Use {\hyperref[prop:cells]{Proposition~\ref*{prop:cells}}}. We have $s_{B^\perp}\ge s-(d-\dim B)$
by the tube bound. When $B\subseteq U$ the stronger bound
$s_{B^\perp}\ge s-(u-\dim B)$ follows by working on the known
$L_0$.

For any ergodic strict $J$, apply (ii) of {\hyperref[prop:classes]{Proposition~\ref*{prop:classes}}}.
Given $(\cP,J)$ the entropy of the projected map for $B_J$
is at most $n\chi s_J+o(n)$, with exact labels in the algebraic
linear case and with at most a bounded list at precision
$\ceil{Dn}$ in the real case. Giving only $B_J$ in place of
$(\cP,J)$ increases the entropy by at most
$I(A;\cP,J\mid B_J)\le I(A;\cP)=o(n)$ by {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}}.
The cell lower bound just proved uses $s_{B_J^\perp}=s_J$:
on $L_0$ the two readings have identical fibres given the
past and $J$. This proves, in particular, the stronger identity
\begin{equation}\label{eq:every-strict}
           \rho(U\ominus J)=\chi s_J
                \qquad\text{for algebraic linear parts},
\end{equation}
and the ordinary grid limit with the same value in the real case.
Taking $J=V$ proves the claims, apart from \eqref{eq:whole}.
\end{proof}

\section{Small normal spaces and dimension three}\label{sec:three}

\subsection{Reading the normal action}

\begin{lemma}\label{lem:fix}
For a fixed finite algebraic orthogonal alphabet in $\R^d$,
take products of length at most $Cn$, allowing inverses,
that carry a specified subspace of dimension at most two
onto another specified subspace. The number of distinct
restrictions to that subspace is at most $(n+1)^{C'}$, uniformly
in the two subspaces. In particular if instead all products
fix the same subspace of codimension at most two pointwise, the
same polynomial bound holds for the full matrices.
\end{lemma}
\begin{proof}
Only dimension two needs proof. Separate by orientation of the
restrictions and multiply on the left by the inverse of a
representative in each group. We have products of length at
most $2Cn$ acting by rotations on the same two-plane. All act
by scalars on one complex line obtained by taking an oriented
orthonormal basis $e_1,e_2$ in the plane and using
$e_1+\mathrm i e_2$. The scalar determines the rotation.

All the scalars are in one number field of bounded degree,
even for a plane with transcendental defining coordinates.
Indeed the unital $\mathbb K$-algebra generated by the relative
products inside the $d$ by $d$ matrices has dimension at most
$d^2$ over the coefficient field. Restriction to the complex
line defines a unital homomorphism to $\mathbb C$. The image
is a finite-dimensional domain over $\mathbb K$, hence a field
$L$ of degree at most $d^2$ over it.
There is an integer $B$ depending only on the
alphabet such that for every scalar $\lambda$ here,
$B^{C_1 n}\lambda$ and $B^{C_1 n}/\lambda$ are algebraic integers:
apply integrality of eigenvalues to the cleared matrix and its
cleared inverse. Under every embedding the logarithm of the modulus
of $\lambda$ is $O(n)$ in absolute value, by the entry bounds
for both matrices. Record the prime ideal valuations at primes
of $L$ over $B$ and the integer parts of these logarithms at all
embeddings. These are boundedly many integers of size $O(n)$
since the degree bounds the ramification indices. All other
finite valuations vanish. Two scalars with the same record have
ratio an algebraic unit, of bounded degree and with all conjugates
of modulus at most two. There are only boundedly many such numbers,
by bounding the integer coefficients of their monic minimal
polynomials. This proves the uniform polynomial count.
\end{proof}

\begin{proof}[Completion of the proof of \cref{th:visible}]
We prove \eqref{eq:whole}. Apply {\hyperref[prop:classes]{Proposition~\ref*{prop:classes}}} to $J=V$
in the exact case. Given the past, within one class the action
$\pi_V O_w$ is already known on $U_n$ by (ii) and $O_w U_n=U$,
since the time is common. On $U_n^\perp$ it is the orthogonal
map to $U^\perp$. If $d-u\le2$, {\hyperref[lem:fix]{Lemma~\ref*{lem:fix}}} leaves only
polynomially many such maps. If $R_O=0$ give the whole
orthogonal product for $o(n)$ bits on average. With this
additional information the linear part of $\pi_V F_w$ is known,
and (i) implies equality of the projected translations within
each refined class. Thus $H(\pi_V F_A\mid\cP)\le n\chi(s-v)+o(n)$.
Use \eqref{eq:cut} to retain just $V$ in the conditioning,
and the unrestricted lower bound for $\rho$ already proved.
Finally $u\ge s$ implies $d-u\le2$ whenever $s>d-3$.
\end{proof}

A related observation will be useful. In dimension three, any
countably valued stationary line or plane transported by the
letters forces $R_O=0$ for algebraic linear parts. Use the
line, or the normal line of the plane. Given it at both
endpoints, {\hyperref[lem:fix]{Lemma~\ref*{lem:fix}}} bounds the number of possible orthogonal maps
by a polynomial: there are two choices of the sign on the line
and polynomially many on its orthogonal complement. The endpoints
need not have finite entropy. Restrict both to a fixed finite
list with arbitrarily high probability and on the remaining
event use the spelling at cost $n\log|\cA|$. Divide by $n$,
then let the list increase.

\subsection{Realized information in a projected map}

We record a pointwise supplement, also giving the input for the
atomic case. It does not require algebraic entries.

\begin{lemma}\label{lem:realized}
For an ergodic lift $B$ put $G_n=\Pi_B F_{W_{[0,n)}}$.
Then almost surely
\[
  \frac{\mathcal I(G_n\mid B)}{n},\
  \frac{\mathcal I(G_n\mid\cP,B)}n\longrightarrow\rho(B).
\]
The same assertion holds for $G_n=O_{W_{[0,n)}}$ with no
subspace supplied and limit $R_O$.
\end{lemma}

\begin{proof}
Write $q_n$ for the table of $G_n$ given $B$. Although the
locations of the labels depend on $B$, at most $|\cA|^n$
entries have positive mass. One can index the values by the
first spelling in a fixed order. A length-$i$ label and $B$
specify $B_i$ and can be composed with any subsequent label
starting at $B_i$, as in \eqref{eq:rho}. Thus any predetermined
block lengths summing to $n$ yield a code: use the successive
$q_j$ at the current subspace and combine weights for identical
outcomes. This is a probability code conditional on $B$.
For the rotation assertion use just the ordinary products.

By \eqref{eq:code} with a uniform spelling code the normalized
information is bounded almost surely eventually. Coding one
letter followed by the next $n$-block, with $o(n)$ overhead
almost surely by \eqref{eq:code} and Borel--Cantelli, gives
$a\le a\circ\sigma$ for its lower limit $a$. Here $\sigma$
denotes the lifted shift. Thus equality holds by stationarity
and $a$ is constant by ergodicity. For a fixed length $b$ use
$b$-blocks with uniform spelling codes at the ends. Average the
resulting almost sure upper bounds over all $b$ offsets. Each
full starting position occurs once. The ergodic theorem for the
integrable block log loss gives an upper limit of at most
$H(G_b\mid B)/b$. Let $b\to\infty$.

If $a<\rho(B)$, take $a<q<\rho(B)$. For fixed $L\ge2$ call a
starting position good if some $j\in[L,M_1]$ there has realized
information at most $qj$ under its $q_j$ table. The good
probability tends to one as $M_1\to\infty$. Greedily code by
such blocks at good positions, using single letters at bad
positions and when fewer than $M_1$ letters remain. Assign a
length $j$ weight $1/(j(j+1))$, and use $q_j$ for a long
block and a uniform code for a singleton. Completed descriptions
of total length $n$ have weight sum at most one by induction
on the remaining length for every initial subspace. Combine
weights for the same final map. Each long block costs per letter
at most $q+\sup_{j\ge L}\log(j(j+1))/j$. The expected fraction
of singletons is at most the bad probability plus $M_1/n$.
Since conditional entropy is bounded by expected code length,
sending $n,M_1,L$ to infinity in that order yields a contradiction.

For full spellings $A$, the same proof gives the unconditional
rate $h$ almost surely, using concatenation. The rate given
$\cP,B$ is also $h$ by {\hyperref[lem:lift]{Lemma~\ref*{lem:lift}}} and the one-letter
chain. The information given just $B$ is between the two up
to $o(n)$ almost surely, by \eqref{eq:code} in the two
nested conditionings. To pass from spellings to maps let
$r(w)=p(A=w\mid\cP,B)/p(A=w\mid B)$ and $r_G$ be the
analogous ratio for the map. Conditional on $(\cP,B)$ the
event
\[
          r(A)\le2^{\epsilon n},\qquad r_G(G_n)>2^{2\epsilon n}
\]
has probability at most $2^{-\epsilon n}$ by summing over
the indicated map classes using their spelling weights given
$B$ alone. Also $r_G(G_n)<2^{-\epsilon n}$ has conditional
probability at most $2^{-\epsilon n}$. Borel--Cantelli gives
the second limit.
\end{proof}

\subsection{Recognizing an atom from its possible rotations}

\begin{proof}[Proof of \cref{th:three}]
When $s=3$ use $s\le R/\chi$. Suppose $s<3$ and $R_O>0$.
By the countable line and plane observation, $V=0$ and either
$u=3$ or $u=0$. In the former case \eqref{eq:visible} gives
$s=R/\chi$. In the latter $s=0$ and $Y_0$ is determined by
the past.

Use the copies in {\hyperref[prop:lifted]{Proposition~\ref*{prop:lifted}}}. We have
$P_c\widetilde U=U=0$. Since $\widetilde U$ has a basis over
$\mathbb K$ and the $c_l$ are linearly independent over that
field, $\widetilde U=0$. Thus $\widetilde Y_0$ is determined by
the past, and the copied system has a strict zero kernel of
rate zero.

Fix almost any past and write $y=\widetilde Y_0$ for its point.
Use the second experiment of \cref{th:motion} for the copies
at a large fixed exponent $D$. The conditional entropy of
$(T,[\widetilde Y_n]_{Dm})$ given $n$ is $o_P(m)$, since
the terminal frame consists of that point alone. On the other
hand $H_P(O_A\mid n)=R_O\E n+o_P(m)$ by {\hyperref[lem:realized]{Lemma~\ref*{lem:realized}}}
and the finite alphabet tail bound. Thus for every sufficiently
large $m$ some $n\in[m,2m]$ and some such label contain
exponentially many distinct orthogonal products with positive
conditional probability. Indeed the mean conditional entropy
given the label is at least $R_O m-o_P(m)$.

Use one representative $w_*$. For these words,
$\widetilde F_w^{-1}(y)$ all lie in the same $Dm$-cell, so
\[
       \widetilde F_w^{-1}(z)-\widetilde F_{w_*}^{-1}(z)=0
\]
is a linear system with residual $O(2^{-Dm})$ at $y$.
Its coefficient matrix has full column rank. Otherwise, since
the times are equal, some nonzero component of a common kernel
vector in the copies gives a common nonzero vector on which
all $O_w^{-1}$ agree. This leaves only polynomially many
products by {\hyperref[lem:fix]{Lemma~\ref*{lem:fix}}}. The system has a unique solution
over $\mathbb K$ within $2^{-Dm+Cm}$ of $y$ by the bounds
in \cref{sec:arithmetic}. Distinct candidate solutions for
$m,m+1$ have separation at least $2^{-C'm}$, independently of
$D$. Choose $D$ sufficiently large. Eventual equality of
consecutive solutions proves that $y$ is over $\mathbb K$.
Thus $Y_0=P_c y$ belongs almost surely to
$(\sum_l c_l\mathbb K)^3$, a countable set.
\end{proof}

\section{Dense rotations that carry no point dimension}\label{sec:examples}

We prove \cref{th:examples}. The first task is geometric. Every
word, including words using auxiliary letters, will occur inside
a word with zero translation and identity rotation. The second
task is probabilistic. We will put arbitrarily high information
rate in the rotations of the blocks between visits to the origin.
We give details of both tasks since replacing exact returns by
close returns need not preserve dimension zero.

\subsection{Rational rotations and returns}

Throughout this section the contraction ratio is $1/5$. Inside
a three-dimensional coordinate space use $Q_0,Q_1$ obtained by
quaternionic conjugation by
\[
                   (1+2\mathsf i)/\sqrt 5,\qquad
                   (1+2\mathsf j)/\sqrt 5
\]
on the imaginary quaternions. Extend by the identity. Their
entries have denominator dividing five. Distinct binary words of
equal length have distinct products. Indeed equality forces the
two products of unnormalized integer quaternions to agree up to
sign, since the norms are the same. Reduce modulo five in the
representation
\[
 \mathsf i=\begin{pmatrix}2&0\\0&-2\end{pmatrix},
 \qquad
 \mathsf j=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
The two generator matrices for $1+2\mathsf i,1+2\mathsf j$
have rank one with distinct images, neither image in either
kernel. The product has the image of its first letter, which
is therefore identified. Cancel in the real quaternions and
repeat. We will use only this equal-length assertion.

On any coordinate pair use complex notation and put
$\pi=2+\mathrm i$, $\bar\pi=2-\mathrm i$. The letters for
clearing denominators on this pair are
\begin{equation}\label{eq:clearing}
    z\mapsto\frac{\pi}{\bar\pi^3}z+1,\qquad
    z\mapsto\frac{\bar\pi z+c}{\pi^3}.
\end{equation}
Here $c$ runs through a fixed finite set of nonzero representatives
of $\Z[\mathrm i]/(\pi^3)$, including a nonzero representative of
the zero class. On every other coordinate the simultaneous rule
is $u\mapsto(u+a)/5$ with $a\in\{1,\ldots,5\}$ chosen separately.
Include all combinations. All entries are rational with only
powers of five in the denominators. The first rotation on the
pair is $\pi^2/\bar\pi^2$ with cosine $-7/25$. It has infinite
order since twice this cosine would otherwise be a rational
algebraic integer. Its powers are dense in the circle, so using
all pairs gives the full closed group $\SO(d)$ by plane rotations.

If $5^N z$ is Gaussian integral, $N$ steps of the first map make
$\bar\pi^{4N}z$ integral, with $z$ now denoting the new point.
For example after $a$ such steps a denominator is
$\pi^{N-a}\bar\pi^{N+3a}$ for $0\le a\le N$. If
$z=w/\bar\pi^b$ for $b>0$, choose $c$ so that
$w+c\bar\pi^{b-1}$ is divisible by $\pi^3$. This is possible
since $\pi,\bar\pi$ are coprime in the Gaussian integers. The
second map gives a denominator $\bar\pi^{b-1}$. Thus at most
$5N$ steps suffice on this pair. Coordinates already integral
outside the pair can be kept integral by choice of $a$, and on
all others the exponent of the denominator increases by at most
one per step. Process a fixed list of pairs covering the coordinates,
reusing a coordinate if necessary. In fixed dimension the resulting
length is $O_d(N+1)$, and all coordinates are integral.

Add the grid letters $x\mapsto u+x/5$,
$u\in\{0,1,2,3,4\}^d$, whose own attractor is $[0,5]^d$.
Include pure letters $x\mapsto Gx/5$ for the chosen pair rotations
and their inverses, for $Q_0,Q_1$ and their inverses, and for
every product $Q_\omega$ of a fixed length $m$. Additional
letters in the non-atomic variant below will use only these
rotations. Finally choose a radius $B$ at least $5/4$ times the
maximum norm of all translations so far, and add
$x\mapsto(x-v)/5$ for all $v\in\Z^d$ of norm at most $B$.
The ball of radius $B$ is invariant, including for these last
letters. Repeated maps can be identified.

For any nonempty word $w$ over the resulting finite alphabet,
$F_w(0)$ lies in this ball with denominator dividing $5^{C|w|}$.
The operations just proved give a prefix $u$ of length
$O(|w|+1)$ taking this value to an integral vector and then to
zero by the last family. They are written in reverse order of
application. There is a word of pure letters for the inverse
rotation of $uw$, also of length $O(|w|+1)$ by reversing the
generator expressions. Appending it on the right gives
\begin{equation}\label{eq:return-block}
 E(w)=u\,w\,(\text{pure letters}),\qquad
                F_{E(w)}(x)=5^{-|E(w)|}x .
\end{equation}
This holds for the final alphabet, with no restriction on the
letters of $w$.

\subsection{Stationary concatenation}

Take $m$ so large that $m-1>d\log 5$. Common blocks are the
$2^{m-1}$ single pure letters $Q_\omega x/5$ whose binary word
of length $m$ starts with zero. Enumerate all nonempty words
$w_j$, $j\ge1$. The rare block labeled by $j$ is $E(w_j)$
followed by the pure letters spelling $1^j0$ in $Q_0,Q_1$.
The binary strings associated to all blocks form a prefix code,
and the rotation of a complete block is precisely the product
indicated by its binary string. Its binary length is bounded by
$m$ times its letter length.

Choose the blocks independently, with law $p_b$ uniform among
common blocks conditional on that class. Give every rare block
some positive probability. We may take these probabilities as
small as needed below. Write $\ell_b$ for block length and
$\bar\ell=\sum_b p_b\ell_b$. Use the stationary concatenation
in letter time: take the current block and position $(b,i)$ with
probability $p_b/\bar\ell$ for $0\le i<\ell_b$ and ordinary
independent blocks on the two sides. Equivalently this is the
stationary Markov chain advancing one position within each
block and choosing a fresh block at its end. It is ergodic by
irreducibility, and its single-state entropy is finite if the
rare probabilities decay sufficiently fast. Its entropy rate
is $H(p_b)/\bar\ell$ by the one-step rule.

From the rotation of a window of length $n$, give also the two
endpoint states, each of bounded mean information. Strip off
their blocks within the window, with the single-block case
understood. The total binary length of the intervening whole
blocks costs $O(\log(n+1))$ bits. The equal-length rotation
property reads the entire binary string and the prefix code
then reads all those block labels. This determines the whole
state window. Since the letters are a factor of the states,
\[
                  R_O=R=h=H(p_b)/\bar\ell>d\log 5
\]
by taking the weighted rare mass sufficiently small. We did
not assume that a letter sequence determines the block boundaries.
Every cylinder has positive probability by \eqref{eq:return-block}.
Every block boundary codes zero by uniform contraction and
the zero translations of whole blocks. Inside a block the
point is determined by its label and the position in it. Thus
$\mu$ is purely atomic, with support the entire attractor.

\subsection{Dependence of the two halves}

Denote the joint law of past and future letters by $P$, their
independent product by $Q$. At the cut use a special state $*$
on a boundary, otherwise the label of the crossing block and
the position of the first future letter in it. The distribution is
\[
 \lambda_*=\bar\ell^{-1},\qquad
 \lambda_{b,i}=p_b/\bar\ell \quad(1\le i<\ell_b).
\]
The two halves are independent given this state. At a boundary
the state gives no information on the next block. Consequently
$I(\cP;\cF)\le H(\lambda)$ can be made arbitrarily small.
Moreover $P\ll Q$. Write $f=dP/dQ$. For every nonnegative
convex $\Phi$ on $[0,\infty)$ with $\Phi(0)=0$,
\begin{equation}\label{eq:convex}
                  \int\Phi(f)\,dQ
                   \le\sum_s\lambda_s^2\Phi(1/\lambda_s).
\end{equation}
Indeed given the past, the conditional future density is a
mixture with posterior state weights. Each state density has
mean one and is bounded by $1/\lambda_s$. Apply Jensen to the
mixture and the chord bound on this interval, then average the
past. Thus $\int f^q dQ\le\sum_s\lambda_s^{2-q}$ for $1\le q<2$.
The sum can be made finite for all such $q$ at once and arbitrarily
close to one for any prescribed $q<2$.

More generally, for any given increasing positive $a$ on
$[1,\infty)$ tending to infinity one can obtain
$\int f^2/a(1+f)\,dQ<\infty$. Take
\[
              \Phi(t)=2\int_0^t\frac{t-u}{a(1+u)}\,du.
\]
It is convex, dominates $t^2/a(1+t)$ and is $o(t^2)$ by dominated
convergence after rescaling. Choose each rare probability small
enough to make its total contribution in \eqref{eq:convex}
summable, uniformly for $1\le\bar\ell\le2$. For example impose
a bound $2^{-j}$ for the $j$th rare block, along with
$p_j\le2^{-j^2-\ell_j^2}$ and the further smallness conditions
below.

For the endpoint obstruction, if the coding law is purely atomic
then $Y_0$ is determined by the past as well as by the future.
Indeed draw two independent futures given the same past and
transport both points to time $-n$ by the common intervening
map. They have the same marginal $\mu$ and their distance is
at most $2M2^{-n\min_a\tau_a}$. If they both lie in a fixed
finite set of atoms of mass $1-\epsilon$ or more, then for
large $n$ they agree, hence also agreed at time zero. Let
$\epsilon$ decrease to zero. Thus under $P$ the two readings
of this variable agree. An atom of mass $a_b$ contributes at
least $a_b^2/a_b^2=1$ to $\int f^2\,dQ$ by Cauchy--Schwarz
on the corresponding diagonal rectangle. There must be
infinitely many atoms when their support contains an open set.
In fact for $s=0$, \eqref{eq:chain-obs} at the zero subspace
already implies that $Y_0$ is a past function, by passing to the
complete future. A variable determined by both halves under
$P\ll Q$ is purely atomic, since the non-atomic part of its
diagonal has product probability zero. These examples do not
satisfy $Q\ll P$.

\subsection{An arbitrarily fast exponential mixing bound}

Let $\beta(n)$ be the total variation distance from independence
of $W_{(-\infty,0)}$ and $W_{[n,\infty)}$. Given $A_0,\epsilon>0$
we can ensure $\beta(n)\le\epsilon\exp(-A_0n)$ for every $n\ge0$.
Let $a_l$ be the block length law. Fix $R_0>\exp(A_0)$ and
choose the rare probabilities to ensure
\[
                      \sum_{l>1}a_l l^2 R_0^{2l}<\delta_0 .
\]
This can plainly be combined with all previous bounds by making
the $j$th rare contribution smaller than $\delta_0 2^{-j}$.
Starting from a boundary, write $u_n$ for the probability of a
boundary at $n$, $u_0=1$. The renewal recursion gives
\[
  \sum_{n\ge0}u_n z^n=\frac{1}{(1-z)G(z)},\qquad
             G(z)=\sum_l a_l(1+\cdots+z^{l-1}).
\]
On $|z|\le R_0$ we have $G-1,G'=O(\delta_0)$, with analyticity
on a larger disk. Subtract $(\bar\ell(1-z))^{-1}$ and use the
derivative bound to remove the pole at one. Cauchy's coefficient
estimate gives $|u_n-\bar\ell^{-1}|\le C\delta_0R_0^{-n}$.
The probability of the state $(b,i)$ at time $n$ from a boundary
is $\id_{\{i\le n\}}u_{n-i}p_b$ for $i<\ell_b$. Summing differences
from $p_b/\bar\ell$ gives $O(\delta_0 R_0^{-n})$, since
$\sum_b p_b\sum_{1\le i<\ell_b}R_0^i=O(\delta_0)$. From this state
the rest of the one-sided process uses the same Markov kernel.

Condition on the cut state. At $*$ use the last bound. At an
interior cut with $r$ steps until the next boundary use the
bound with $n-r$ in place of $n$ when $r\le n$, and one
otherwise. The total mass of the latter states is
$O(\delta_0 R_0^{-n})$, and the mean of $R_0^r$ on interior
states with their original weights is $O(\delta_0)$. Past
and future are independent given the cut state, so averaging
the conditional future distances bounds $\beta(n)$. Small
enough $\delta_0$ gives the assertion.

\subsection{A non-atomic variant}

Suppose $d\ge4$ and choose $Q_0,Q_1$ on the last three coordinates,
fixing $e_1$. Before constructing \eqref{eq:return-block} include
letters
\[
                  x\longmapsto b e_1+Q_\omega x/5,\qquad
                  b=1,2,\quad |\omega|=m .
\]
Use the preceding construction of $E(w)$ on this enlarged
alphabet. We now concatenate blocks using a zero entropy
schedule. On the two-torus translate by $(\alpha,\gamma)$ with
$1,\alpha,\gamma$ rationally independent and use Haar probability.
Partition the first circle into a hidden-letter interval and
countably many positive intervals assigned to the blocks $E(w_j)$.
The latter can have arbitrarily small total length weighted by
the block lengths, and finite partition entropy. In the hidden
interval use the single displayed letter with $b$ given by the
half-circle of the second phase. Suspend in letter time by the
specified integer block lengths with the stationary length
bias. The suspension is ergodic since its return map on the boundary
is ergodic. The finite letter record that suppresses the random
string choices has entropy rate zero. Here are details handling
the unbounded lengths. Under Haar probability the first $n$
block names have entropy $o(n)$. Keeping only finitely many of
the first-circle intervals and merging all others, the $n$ names
are determined by a rectangular partition with $O(n^2)$ cells
for each fixed truncation. The discarded conditional entropy
per name tends to zero by the finite entropy of the interval
partition. Choose the intervals so the length-biased starting
block and position also have finite entropy. Conditional on
each specified starting state, the torus law is Haar restricted
to the corresponding positive-measure atom and normalized.
The first $n$ block names still have entropy $o(n)$, by
conditioning the preceding estimate on that fixed atom.
Together with the position they determine the length-$n$ letter
record. For this finite record divided entropy is uniformly
bounded by the log alphabet size, so we can average the fixed-state
conclusion and add the finite initial entropy.

Independently take an iid sequence of uniform $m$-bit strings
in letter time. Use it for $\omega$ only at the hidden positions.
The resulting process is stationary ergodic since the independent
Bernoulli shift is mixing. The finite letter record specifying
the nonhidden letters and indicating the hidden positions and
their $b$ values has entropy rate zero. Every boundary point
lies on the line $\R e_1$ since all complete blocks preserve the
line and the maps contract. On this line the block action is
independent of $\omega$. Changing all hidden strings to a fixed
string leaves the point unchanged, including inside any $E(w_j)$.
The finite zero entropy record up to $n$ thus determines $Y_0$
to $O(5^{-n})$, giving $s=0$ by \eqref{eq:base-info}.

Condition on the two torus phases and the position within the
starting block. This fixes the entire schedule. Strip off any
known incomplete pieces of the deterministic blocks. The rotation
of the window determines the concatenated hidden binary string,
since the full intervening $E(w_j)$ have identity rotation and
the binary length is known. Consequently $H(O_A)\ge n\theta m$,
where $\theta$ is the stationary probability of a hidden position.
Conversely $H(A)\le n\theta m+o(n)$ by using the finite record.
Taking $\theta$ close to one gives the claimed rates. All
cylinders are positive by construction.

Finally fix only the first phase and position within the
starting block. The second phase remains Haar since the roof
depends only on the first phase. Among subsequent hidden blocks
the corresponding translates of the second phase are dense in
the circle, by density of the two-torus orbit and the open hidden
interval. Any two distinct initial second phases therefore give
different $b$ readings somewhere. From the next complete boundary
the first discrepancy dominates all later ones since
$\sum_{j\ge1}5^{-j}=1/4$. The initial incomplete block, if any,
acts by an injective fixed map on the line. When starting on a
hidden letter we use that boundary itself for the comparison.
This proves non-atomicity and finishes \cref{th:examples}.

\end{document}